\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{booktabs}
\usepackage[top=23mm,bottom=24mm,left=25mm,right=25mm,headsep=6mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{fancyhdr}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={An o(log² n)-Competitive Randomized Algorithm for Online Metric Matching},pdfauthor={Tsubasa Harada}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{requirement}{Requirement}
\newenvironment{pf}[1]{\begin{proof}[Proof of #1]}{\end{proof}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\ball}{\mathcal B}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\cost}{cost}
\newcommand{\MatchInSubtree}{\mathsf{MatchInSubtree}}
\newcommand{\SelectChild}{\mathsf{SelectChild}}
\newcommand{\SelectLocation}{\mathsf{SelectLocation}}
\newcommand{\Schedule}{\mathsf{Schedule}}

\title{\bfseries An $o(\log^2 n)$-Competitive Randomized Algorithm\\for Online Metric Matching}
\author{Tsubasa Harada\\
  Institute of Science Tokyo\\
  \texttt{harada.t.30af@m.isct.ac.jp}}
\date{}
\begin{document}
\maketitle
\begin{abstract}

In online metric matching, $n$ servers are initially placed in a metric space, and $n$ requests arrive sequentially. Each request must be matched immediately and irrevocably to an unused server. The goal is to minimize the sum of the distances between requests and their matched servers. We give an $O((\log n/\log\log n)^2)$-competitive randomized algorithm for general metrics. This is the first improvement over the $O(\log^2 n)$ upper bound established by Bansal et al.\ in 2007. When the $n$ servers are placed at $m$ distinct sites, the same algorithm achieves an expected competitive ratio of $O((\log m/\log\log m)^2)$.
\end{abstract}

\section{Introduction}
In online metric matching (OMM), $n$ servers are initially placed in a metric space, and $n$ requests arrive sequentially. Each request must be matched immediately and irrevocably to an unused server. The goal is to minimize the sum of the distances between requests and their matched servers.

We measure the performance of an online algorithm by its competitive ratio. A randomized algorithm has expected competitive ratio at most $\alpha$ if, for every fixed request sequence, its expected cost is at most $\alpha$ times the cost of an optimal offline matching computed with full knowledge of the request sequence.

In 2007, Bansal et al.~\cite{bbgn07,bbgn} gave a randomized algorithm for OMM on general metrics with an expected competitive ratio of $O(\log^2 n)$. We give the first improvement over this bound, reducing it to $O((\log n/\log\log n)^2)$. In fact, our guarantee depends only on the number of distinct server sites.

\begin{theorem}[Main theorem]\label{th:main}
There exists a randomized algorithm for OMM on general metrics with expected competitive ratio
\[
 O\!\left(\left(\frac{\log m}{\log\log m}\right)^2\right),
\]
where $m$ is the number of distinct sites at which the $n$ servers are placed.
\end{theorem}

By treating the number of servers at each site as its capacity, we also obtain a guarantee for online transportation (OTR).

\subsection{Related Work}
\paragraph{Online metric matching.}
Kalyanasundaram and Pruhs~\cite{kp} and, independently, Khuller, Mitchell, and Vazirani~\cite{kmv} showed that the optimal deterministic competitive ratio for OMM on general metrics is $2n-1$.

For randomized algorithms, Meyerson, Nanavati, and Poplawski~\cite{mnp} obtained an expected competitive ratio of $O(\log^3 n)$. Bansal, Buchbinder, Gupta, and Naor~\cite{bbgn07,bbgn} improved this bound to $O(\log^2 n)$. A lower bound of $\Omega(\log n)$ holds even on the uniform metric, in which all distances between distinct points are equal~\cite{bbgn}.

\paragraph{Online transportation.}
In OTR, introduced by Kalyanasundaram and Pruhs~\cite{otr}, the $n$ servers are placed at $m$ distinct locations, called \emph{server sites}. The capacity of site $x$ is the number $b_x$ of servers at $x$. The algorithm assigns each request to a site upon arrival and may assign at most $b_x$ requests to each site $x$. Unit capacities give OMM with $n$ distinct server sites. With large capacities, $m$ can be much smaller than the total number $n$ of servers. This makes it important to obtain competitive ratios that depend only on the number $m$ of server sites.

Harada and Itoh~\cite{hi} gave the first $O(m)$-competitive deterministic algorithm for OTR on general metrics. Arndt, Moseley, Pruhs, and Uetz~\cite{ampu} subsequently showed that the Work Function Algorithm achieves a competitive ratio of $2m-1$, settling the optimal deterministic competitive ratio.

For randomized algorithms, Kalyanasundaram, Pruhs, and Stein~\cite{kps} proposed a reduction from hierarchically separated trees (HSTs) to uniform metrics. Gor, Roy, and Varadarajan~\cite[Appendices B and C]{grv} gave an example on which this reduction yields an expected competitive ratio of $\Omega(\log^2 m)$ on an HST. They also gave a different algorithm that achieves an expected competitive ratio of $O(\log m)$ on HSTs with $m$ leaves. Combining their algorithm with the randomized embedding of Fakcharoenphol, Rao, and Talwar~\cite{frt} gives an expected competitive ratio of $O(\log^2 m)$ on general metrics.

\subsection{Technical Overview}
\paragraph{The previous approach.}
The algorithm of Bansal et al.~\cite{bbgn} incurs two logarithmic factors in its $O(\log^2 n)$ competitive ratio. A randomized embedding of the original metric into an HST incurs expected distortion $O(\log n)$. The algorithm for OMM on the resulting HST incurs a further factor of $O(\log n)$.

The $O(\log n)$ bound on expected distortion is tight in the worst case~\cite{frt}. Moreover, even the uniform metric, a special case of an HST, admits a lower bound of $\Omega(\log n)$ on the randomized competitive ratio for OMM. Thus, multiplying separate worst-case bounds for these two steps cannot improve on $O(\log^2 n)$.

\paragraph{Partitioning less often.}
An HST embedding recursively partitions the point set into clusters, halving the upper bound on their radii at each level. If two points first fall into different children of a cluster with radius bound $R$, their tree distance is $\Theta(R)$. Distortion can therefore be large when nearby points are separated high in the tree.

This suggests partitioning only once every $k$ levels, giving nearby points fewer opportunities to be separated.

In an HST, however, skipping levels can increase distortion. Suppose we partition a parent with radius bound $R$ directly into children with radius bound $r=R/2^k$. Two points at distance $\Theta(r)$ in the original metric still have tree distance $\Theta(R)$ if they fall into different children. A single partition can thus stretch their distance by a factor of $\Theta(2^k)$.

\paragraph{Giving up the symmetry of an HST.}
We keep the tree of recursive partitions and use the original metric to measure distances between children.

Consider the same partition with $r=R/2^k$. For each child $B$, choose a representative $x_B$ within distance $O(r)$ of every point in $B$. Writing $d$ for the original metric, define the distance between distinct children $B,C$ by
\[
 \rho(B,C)=d(x_B,x_C)+2r.
\]
For any $x\in B,\ y\in C$, the triangle inequality gives
\begin{align*}
 \rho(B,C)&\le d(x_B,x)+d(x,y)+d(y,x_C)+2r\\
 &\le d(x,y)+O(r).
\end{align*}
Thus, even when we skip many levels, the additive increase in distance is only $O(r)=O(R/2^k)$.

This change costs us a useful symmetry. In an HST, all siblings are equidistant. When a request arriving in one child must be assigned to another, the cost of crossing between children is the same for every choice of destination. In our construction, this cost can vary considerably with the destination.

The less often we partition, the wider the range of distances between siblings can be. This makes it harder to choose a child online. At the extreme, if the root has one child for each point, choosing a child amounts to solving the original OMM problem.

\begin{table}[!ht]
\centering
\setlength{\abovecaptionskip}{0pt}
\setlength{\belowcaptionskip}{6pt}
\caption{A qualitative comparison of the two approaches.}\label{tab:approaches}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
 & \textbf{Previous approach} & \textbf{Our approach} \\
\midrule
Partition frequency & Every level & Selected levels \\
Distances between siblings & Uniform & Based on the original metric \\
Expected loss due to partitioning & Larger & Smaller \\
Difficulty of online child selection & Lower & Higher \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{The trade-off between partition frequency and child selection.}
The key observation is that the reduction in expected loss from partitioning can outweigh the extra cost of choosing a child online (Table~\ref{tab:approaches}).

To see why, suppose we partition at each level with probability $1/k$. If choosing a child online incurs a factor of $\alpha(k)$ whenever we partition, the combined factor in the expected cost at a given level is
\[
 \frac{1}{k}\cdot\alpha(k).
\]
Thus, even if $\alpha(k)$ exceeds the previous $O(\log n)$ bound, we have room for improvement provided that
\[
 \alpha(k)=o(k\log n).
\]

Exploiting this trade-off poses two challenges.

\paragraph{At which levels should we partition?}
Consider a level with radius bound $r$. The probability of separating two nearby points depends on how quickly the number of points in a ball grows as its radius varies around $r$. We therefore choose the partition levels for each point according to the growth of balls centered at that point. If we made these choices independently, nearby points could end up in different children simply because we chose different levels for them.

We formulate the choice of levels as an online scheduling problem and give a randomized algorithm that is likely to select the same levels for nearby points.

\paragraph{How can we choose a child when distances span several scales?}
We assign a random price to each child and use both distances and prices to select the destination. To influence the choice between distant children, price fluctuations must be large enough to compete with the distances involved. Independent fluctuations of this magnitude could create large price differences even between nearby children.

We therefore let nearby children share randomness at large scales. Whenever two prices change by the same amount, their difference stays fixed. This lets us combine random contributions from several distance scales in a single price for each child.

\clearpage
\section{Problem Setting and Notation}
Let $(X,d)$ be a metric space and $S\subseteq X$ the set of server sites, with $m=|S|$. Each site $x\in S$ hosts $b_x$ servers, where $b_x$ is a positive integer. There are $n=\sum_{x\in S}b_x$ servers in total. The algorithm knows the server configuration in advance.

We consider an oblivious adversary that knows the algorithm and fixes the entire request sequence $(r_1,\ldots,r_n)\in X^n$ in advance, independently of the realization of the algorithm's random bits. Upon the arrival of request $h$, the algorithm irrevocably chooses a site $s_h\in S$ based on the requests $r_1,\ldots,r_h$ seen so far and its own randomness. It may choose each site $x\in S$ at most $b_x$ times. Write
\[
 \ALG=\sum_{h=1}^n d(r_h,s_h),\qquad
 \OPT=\min_{\substack{(y_1,\ldots,y_n)\in S^n\\\text{subject to site capacities}}}\sum_{h=1}^n d(r_h,y_h).
\]
The expected competitive ratio is at most $\alpha$ if $\E[\ALG]\le\alpha\OPT$ for every request sequence. The expectation is over the algorithm's randomness for a fixed sequence. By the reduction of Meyerson, Nanavati, and Poplawski~\cite[proof of Theorem 4.3]{mnp}, it suffices to consider instances in which $r_h\in S$ for every $h$.

Throughout, we take $m$ sufficiently large and write $L=\ln m$. We write $f\lesssim g$ if $f$ is bounded above by an absolute constant times $g$. We use $\gtrsim$ for the reverse inequality and $\asymp$ when both hold. We write $v_+=\max\{v,0\}$ and use $\ind{\cdot}$ for the indicator of an event.

\section{Algorithmic Framework and Three Goals}\label{sec:frame}
\subsection{Data associated with the partition tree}\label{sub:treedata}
Before any requests arrive, we recursively partition the set $S$ at random to form a rooted tree. The root is $S$. The children of each internal node partition its set of sites, and every branch ends in a singleton leaf. We use $A$ for both a node and its set of sites. A node with a single child is distinct from that child even though their sets coincide. We write $\ch(A)$ for the set of children and $b(A)=\sum_{x\in A}b_x$ for the total number of servers at the node.

For distinct children $B,C\in\ch(A)$, we want to estimate the cost of assigning $x\in B$ to $y\in C$, namely $d(x,y)$, using only $B,C$.

\paragraph{Assumptions on the partition tree.}
Each node $A$ has an integer index $j_A$ and scale $2^{-j_A}$. We assume that each child $B\in\ch(A)$ satisfies $j_B>j_A$ and has a representative $x_B\in A$ such that
\[
 d(x,x_B)\le 2\cdot 2^{-j_B}\qquad(x\in B).
\]
We construct such a tree in Section~\ref{sec:tree}.

Consider the route from $x$ to $y$ through the representatives $x_B,x_C$. Define a metric on $\ch(A)$ by
\[
 \rho(B,C)=
 \begin{cases}
 0&B=C,\\
 d(x_B,x_C)+2^{-j_B}+2^{-j_C}&B\ne C
 \end{cases}.
\]
Indeed, if $B\ne C$, then for any $x\in B,y\in C$ we have
\[
 d(x,y)\le 2\cdot2^{-j_B}+d(x_B,x_C)+2\cdot2^{-j_C}\le2\rho(B,C).
\]
For distinct $B,C,D$, the triangle inequality for $d$ gives $\rho(B,C)\le\rho(B,D)+\rho(D,C)-2\cdot2^{-j_D}\le\rho(B,D)+\rho(D,C)$.

To evaluate offline assignments we use a second metric on $\ch(A)$, denoted by $\delta_A$, which we call the \emph{comparison metric}. We take $\delta_A$ as given in this section. In Section~\ref{sub:metric} we construct it from $\rho$.

\subsection{The recursive procedure and its subroutines}\label{sub:procedures}
When the $h$-th request $r_h$ arrives, we run $s_h\gets\MatchInSubtree(S,r_h)$ at the root $S$. We count calls to $\MatchInSubtree(A,\cdot)$ separately for each node $A$. We write $r_t^A\in A$ and $s_t^A\in A$ for the input and output of the $t$-th call and $t_{\max}(A)$ for the total number of calls.

\paragraph{Leaves.}
A leaf $A=\{x\}$ is the base case of the recursion. Here $\MatchInSubtree(A,r_t^A)$ always returns $x$.

\paragraph{Internal nodes.}
At an internal node $A$, let $B_t$ be the child containing the $t$-th request $r_t^A$. For each child $B\in\ch(A)$, let $N_t(B)$ be the number of requests among the first $t$ received by $A$ that arrived in $B$. Thus
\[
 N_t(B)=\sum_{i=1}^{t}\ind{B_i=B}.
\]
The procedure $\MatchInSubtree(A,\cdot)$ uses two types of subroutines.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \textbf{Child selection.} One instance of $\SelectChild(A,\cdot)$ takes the child $B_t$ and returns the child $C_t\in\ch(A)$ that will supply a server.
\item \textbf{Site selection.} Each $C\in\ch(A)$ has its own instance of $\SelectLocation(C,\cdot)$. On its $\ell$-th call it takes $u_\ell\in C\cup\{\bot\}$ and returns a server site $s_\ell^{\rm pos}\in C$.
\end{itemize}
We call an input $u_\ell\in C$ to the site selection procedure an \emph{ordinary request} and an input $u_\ell=\bot$ a \emph{special request}.

\paragraph{Input conditions.}
For child selection we allow any sequence $(B_t)_{t=1}^{t_{\max}(A)}$ with $t_{\max}(A)\le b(A)$. A sequence $(u_\ell)_{\ell=1}^{\ell_{\max}}$ for site selection is \emph{admissible} if $\ell_{\max}\le b(C)$ and $\sum_{\ell=1}^{\ell_{\max}}\ind{u_\ell=y}\le b_y$ for every $y\in C$.

\paragraph{Requirements on the subroutines.}
Both requirements must hold for every realization of the randomness.
\pdfbookmark[3]{Requirement 1. Child selection}{req.child.bookmark}
\begin{requirement}[Child selection]\label{req:child}
For any input sequence $(B_t)_t$ of length at most $b(A)$, $\SelectChild(A,\cdot)$ must return children $C_t$ online subject to both of the following conditions.
\[
 \sum_{t=1}^{t_{\max}(A)}\ind{C_t=C}\le b(C)\quad(C\in\ch(A)),\qquad
 N_t(B_t)>b(B_t)\ \Longrightarrow\ C_t\ne B_t .
\]
\end{requirement}
\pdfbookmark[3]{Requirement 2. Site selection}{req.pos.bookmark}
\begin{requirement}[Site selection]\label{req:pos}
For every admissible input sequence, $\SelectLocation(C,\cdot)$ must return sites online such that, for each $y\in C$, we have $\sum_{\ell=1}^{\ell_{\max}}\ind{s_\ell^{\rm pos}=y}\le b_y$.
\end{requirement}

\paragraph{Processing a request at an internal node.}
The procedure $\MatchInSubtree(A,r_t^A)$ acts as follows.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item \textbf{Recursive call.} If $N_t(B_t)\le b(B_t)$, pass $r_t^A$ to child $B_t$. This is call number $N_t(B_t)$ to $B_t$.
\[
 r_{N_t(B_t)}^{B_t}\gets r_t^A,\qquad
 s_{N_t(B_t)}^{B_t}\gets\MatchInSubtree(B_t,r_t^A).
\]
\item \textbf{Child selection.} Always run $C_t\gets\SelectChild(A,B_t)$.
\item \textbf{Site selection.} For the $\ell$-th call to the site selection procedure at $C_t$, supply the following input $u_\ell$ and return the output of that call.
\[
 u_\ell=
 \begin{cases}
 s_{N_t(B_t)}^{B_t} & C_t=B_t\ \text{(ordinary request)},\\
 \bot & C_t\ne B_t\ \text{(special request)},
 \end{cases}
 \qquad
 \begin{aligned}
 s_\ell^{\rm pos}&\gets\SelectLocation(C_t,u_\ell),\\
 s_t^A&\gets s_\ell^{\rm pos}.
 \end{aligned}
\]
\end{enumerate}
Step~1 skips the recursive call when $N_t(B_t)>b(B_t)$. In that case, Requirement~\ref{req:child} gives $C_t\ne B_t$, so $u_\ell=\bot$ in Step~3.

\subsection{Three performance goals}
Before the first request arrives, we construct the partition tree and determine the scales, representatives, and comparison metrics. We use $\mathcal T$ to denote the tree together with all the information computed in this preprocessing step. At each internal node $A$ we then assign one random stream to $\SelectChild(A,\cdot)$ and one to the instance of $\SelectLocation(C,\cdot)$ for each $C\in\ch(A)$. All these streams are mutually independent.

We verify Requirements~\ref{req:child} and~\ref{req:pos} for child and site selection in Lemmas~\ref{lem:aug} and~\ref{lem:cascade}, respectively. To bound the competitive ratio, we also establish the following three expected cost bounds.

\pdfbookmark[3]{Goal 1. Partition tree}{goal1.bookmark}
\paragraph{Goal 1. Performance of the partition tree.}
We call a pair $(x,y)$ consisting of a request site $x\in S$ and its destination $y\in S$ in an optimal matching an \emph{optimal edge}. For any $x\ne y$, trace the two sites down from the root. Let $A$ be the first node at which they lie in distinct children $B\ni x,C\ni y$. For an internal node $V$, write $\diam(\delta_V)=\max_{D,D'\in\ch(V)}\delta_V(D,D')$ for the diameter of its children in the comparison metric. Define
\[
 \Pi(x,y)=\delta_A(B,C)+
 \sum_{\substack{V\text{ is a proper descendant of }A\\V\text{ is internal},\ x\in V}}
 \diam(\delta_V),\qquad \Pi(x,x)=0 .
\]
The first term is the cost at $A$ of sending the request from $B$ to $C$. Below $A$, the request may also be passed recursively to nodes $V$ containing $x$. The second term bounds the cost at each such $V$ by $\diam(\delta_V)$. For all $x,y\in S$ we will show that
\begin{equation}\label{goal:tree}
 \E_{\mathcal T}[\Pi(x,y)]\lesssim\frac{L^2}{(\ln L)^2}d(x,y).
\end{equation}
The expectation is over the construction of $\mathcal T$ for fixed $x,y$.

\pdfbookmark[3]{Goal 2. SelectLocation}{goal2.bookmark}
\paragraph{Goal 2. Performance of $\SelectLocation$.}
For $\SelectLocation(C,\cdot)$, fix any admissible input sequence $(u_\ell)_{\ell=1}^{\ell_{\max}}$ and let $e=\sum_{\ell=1}^{\ell_{\max}}\ind{u_\ell=\bot}$ be the number of special requests. We will bound the total cost of ordinary requests by showing that
\begin{equation}\label{goal:pos}
 \E\biggl[\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})\biggr]\lesssim eL^{0.82}2^{-j_C}.
\end{equation}
Here we fix $\mathcal T$ and the input sequence $(u_\ell)_\ell$ and take the expectation over the randomness of $\SelectLocation(C,\cdot)$.

\pdfbookmark[3]{Goal 3. SelectChild}{goal3.bookmark}
\paragraph{Goal 3. Performance of $\SelectChild$.}
For $\SelectChild(A,\cdot)$ with input sequence $(B_t)_{t=1}^{t_{\max}(A)}$, let the \emph{comparison assignment} $M_A$ be any offline assignment respecting the capacities of the children. Write $C_t^\star$ for the destination of request $t$. For the output sequence $(C_t)_t$, we will show that
\begin{equation}\label{goal:child}
 \E\biggl[\sum_t\bigl(\rho(B_t,C_t)+L^{0.82}2^{-j_{C_t}}\ind{B_t\ne C_t}\bigr)\biggr]
 \lesssim\cost_{\delta_A}(M_A):=\sum_t\delta_A(B_t,C_t^\star).
\end{equation}
Here we fix $\mathcal T$, the input sequence $(B_t)_t$, and the comparison assignment $M_A$ and take the expectation over the randomness of $\SelectChild(A,\cdot)$. When $B_t\ne C_t$, the procedure $\SelectLocation(C_t,\cdot)$ receives one special request. The second term $L^{0.82}2^{-j_{C_t}}$ then corresponds to the right-hand side of~\eqref{goal:pos} with $C=C_t$ and $e=1$.

\subsection{Why the three bounds suffice}\label{sub:reduce}
\begin{proposition}\label{prop:reduce}
Under the assumptions of Section~\ref{sub:treedata}, if child selection satisfies Requirement~\ref{req:child} and site selection satisfies Requirement~\ref{req:pos}, then the assignment at the root is feasible. If, in addition, \eqref{goal:tree}, \eqref{goal:pos}, and \eqref{goal:child} hold, we obtain the competitive ratio of Theorem~\ref{th:main}.
\end{proposition}
\begin{pf}{Proposition~\ref{prop:reduce}}
\textbf{Feasibility.}
Fix $\mathcal T$. This determines, for each node $A$, its input sequence $(r_t^A)_{t=1}^{t_{\max}(A)}$. We prove by induction from the leaves to the root that at each node $A$ the output of $\MatchInSubtree(A,\cdot)$ respects the capacities.

At the root, $t_{\max}(S)=n=b(S)$. For every other node $A$, Step~1 of Section~\ref{sub:procedures} gives $t_{\max}(A)\le b(A)$. A leaf $A=\{x\}$ therefore returns $x$ exactly $t_{\max}(A)\le b_x$ times.

At an internal node $A$, we check that the input sequence for site selection at each child $C$ is admissible. First, Requirement~\ref{req:child} gives
\[
 \ell_{\max}=\sum_t\ind{C_t=C}\le b(C).
\]
Next, for each $y\in C$,
\begin{align*}
 \sum_{\ell=1}^{\ell_{\max}}\ind{u_\ell=y}
 &=\sum_{t:\,B_t=C_t=C}\ind{s_{N_t(C)}^C=y}\\
 &\le\sum_{i=1}^{t_{\max}(C)}\ind{s_i^C=y}
 \le b_y .
\end{align*}
The equality follows from Step~3. The first inequality extends the sum to all calls to $C$ in Step~1, and the second uses the induction hypothesis for $C$. We may therefore apply Requirement~\ref{req:pos} to obtain
\[
 \sum_t\ind{s_t^A=y}
 =\sum_{\ell=1}^{\ell_{\max}}\ind{s_\ell^{\rm pos}=y}\le b_y .
\]
In particular, the assignment at the root is feasible.

\paragraph{Decomposing the cost of a request.}
At node $A$, suppose that processing request $t$ in Step~3 calls $\SelectLocation(C_t,\cdot)$ for the $\ell$-th time at $C_t$. If $B_t=C_t$, routing through the output $u_\ell$ of Step~1 gives
\begin{align*}
 d(r_t^A,s_t^A)
 &\le d(r_t^A,u_\ell)+d(u_\ell,s_t^A)\\
 &=d(r_{N_t(B_t)}^{B_t},s_{N_t(B_t)}^{B_t})+d(u_\ell,s_\ell^{\rm pos}).
\end{align*}
If $B_t\ne C_t$, we have $r_t^A\in B_t$ and $s_t^A\in C_t$. Routing through the representatives $x_{B_t},x_{C_t}$ from Section~\ref{sub:treedata} gives
\begin{align*}
 d(r_t^A,s_t^A)
 &\le d(r_t^A,x_{B_t})+d(x_{B_t},x_{C_t})+d(x_{C_t},s_t^A)\\
 &\le 2\cdot2^{-j_{B_t}}+d(x_{B_t},x_{C_t})+2\cdot2^{-j_{C_t}}\\
 &\le 2\rho(B_t,C_t).
\end{align*}

Write the total assignment cost at node $A$ as $\cost(A)=\sum_{t=1}^{t_{\max}(A)}d(r_t^A,s_t^A)$. Combining the two cases gives
\begin{align*}
 \cost(A)
 &\le \sum_{t:\,B_t=C_t}d(r_{N_t(B_t)}^{B_t},s_{N_t(B_t)}^{B_t})
    +2\sum_{t:\,B_t\ne C_t}\rho(B_t,C_t)\\
 &\qquad+\sum_{C\in\ch(A)}\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos}).
\end{align*}
The last sum accounts for ordinary requests to the site selection procedure at each $C$. Extending the first sum to all recursive calls in Step~1 gives
\begin{align*}
 \sum_{t:\,B_t=C_t}d(r_{N_t(B_t)}^{B_t},s_{N_t(B_t)}^{B_t})
 &\le\sum_{t:\,N_t(B_t)\le b(B_t)}d(r_{N_t(B_t)}^{B_t},s_{N_t(B_t)}^{B_t})\\
 &=\sum_{B\in\ch(A)}\cost(B).
\end{align*}
Using also $\rho(B_t,B_t)=0$, we obtain
\begin{equation}\label{eq:node-cost}
 \cost(A)-\sum_{B\in\ch(A)}\cost(B)
 \le 2\sum_t\rho(B_t,C_t)
 +\sum_{C\in\ch(A)}\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos}).
\end{equation}

\paragraph{Applying Goal 2.}
At $A$, fix the sequence $(C_t)_t$ returned by child selection and, for each child $C$, the sequence $(s_i^C)_i$ of recursive outputs. This determines the inputs to $\SelectLocation(C,\cdot)$ in Step~3. The number of special requests among them is
\[
 \sum_{\ell=1}^{\ell_{\max}}\ind{u_\ell=\bot}
 =\sum_{t:\,C_t=C}\ind{B_t\ne C}.
\]
Thus for each $C$, Goal~2, equation~\eqref{goal:pos}, gives
\[
 \E_{\SelectLocation(C,\cdot)}\biggl[
 \sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})\biggr]
 \lesssim L^{0.82}2^{-j_C}\sum_{t:\,C_t=C}\ind{B_t\ne C}.
\]
Here the expectation is over the randomness of site selection at $C$. Summing the right-hand side over all children gives
\[
 \sum_{C\in\ch(A)}L^{0.82}2^{-j_C}\sum_{t:\,C_t=C}\ind{B_t\ne C}
 =\sum_t L^{0.82}2^{-j_{C_t}}\ind{B_t\ne C_t}.
\]
Each $t$ occurs exactly once, in the sum for $C=C_t$.

\paragraph{Applying Goal 3.}
Keeping $\mathcal T$ fixed, we now average over $(C_t)_t$ and the sequences $(s_i^C)_i$ as well. This gives
\begin{align*}
 &\E\biggl[\cost(A)-\sum_{B\in\ch(A)}\cost(B)\,\biggm|\,\mathcal T\biggr]\\
 &\quad\le\E\biggl[2\sum_t\rho(B_t,C_t)
 +\sum_{C\in\ch(A)}\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})
 \,\biggm|\,\mathcal T\biggr]\\
 &\quad\lesssim
 \E\biggl[\sum_t\bigl(\rho(B_t,C_t)+L^{0.82}2^{-j_{C_t}}\ind{B_t\ne C_t}\bigr)
 \,\biggm|\,\mathcal T\biggr]\\
 &\quad\lesssim \cost_{\delta_A}(M_A).
\end{align*}
The second line follows from \eqref{eq:node-cost}. The third uses Goal~2 for site selection. Only the randomness of child selection remains, so the last line follows by applying Goal~3 to any comparison assignment $M_A$, as in \eqref{goal:child}.

\paragraph{Cost at the root.}
Every node except the root has a unique parent, so
\begin{align*}
 \sum_{A:\,\text{internal}}\biggl(\cost(A)-\sum_{B\in\ch(A)}\cost(B)\biggr)
 &=\sum_{A:\,\text{internal}}\cost(A)-\sum_{B\ne S}\cost(B)\\
 &=\cost(S)-\sum_{B:\,\text{leaf}}\cost(B)=\ALG .
\end{align*}
The last equality uses the fact that leaves have zero cost. Summing the expected cost bounds over all internal nodes yields
\begin{equation}\label{eq:telescope}
 \E[\ALG\mid\mathcal T]
 \lesssim\sum_{A:\,\text{internal}}\cost_{\delta_A}(M_A).
\end{equation}

\paragraph{Constructing the comparison assignment $M_A$.}
Independently of the partition tree $\mathcal T$, fix an optimal matching $M^\star$ for the entire instance. For the $h$-th request $r_h$ in the original sequence, write $s_h^\star$ for its destination under $M^\star$. At each internal node $A$, construct $M_A$ for the requests reaching that node in two steps.

First, whenever $s_h^\star\in A$, assign $r_h$ to the child containing $s_h^\star$. Then process the requests $r_h$ with $s_h^\star\notin A$ in order of arrival, assigning each to a child with spare capacity. Break ties in a fixed order.

Since $M^\star$ respects site capacities, the first step assigns to each child $C$ at most $b(C)$ requests. Since $t_{\max}(A)\le b(A)=\sum_{C\in\ch(A)}b(C)$, the second step can accommodate all remaining requests.

\paragraph{Total cost of the comparison assignments.}
A request may have different indices at different nodes. We therefore group the terms on the right of \eqref{eq:telescope} by the index $h$ in the original sequence. At an internal node $V$, denote the cost under $M_V$ of request $r_h$ by $c_V(h)$. If $r_h$ reaches $V$, let $D\in\ch(V)$ be the child containing $r_h$ and $E\in\ch(V)$ its destination under $M_V$. Then $c_V(h)=\delta_V(D,E)$. Otherwise set $c_V(h)=0$.

If $r_h=s_h^\star$, then at each node reached by $r_h$ we have $D=E$, so the cost is zero. If $r_h\ne s_h^\star$, let $A$ be the first node separating the two sites, with $r_h\in B$ and $s_h^\star\in C$ for $B,C\in\ch(A)$.
\begin{itemize}
 \setlength{\itemsep}{1pt}
\item At any proper ancestor $V$ of $A$, both sites lie in the same child. If $r_h$ reaches this node, the first step assigns it to that child, so $c_V(h)=0$.
\item If $r_h$ reaches $A$, the first step assigns it from $B$ to $C$, so $c_A(h)=\delta_A(B,C)$. In either case $c_A(h)\le\delta_A(B,C)$.
\item Below $A$, request $r_h$ can reach only nodes satisfying $r_h\in V$. At each such $V$ we have $s_h^\star\notin V$, so any choice in the second step costs at most the diameter, i.e., $c_V(h)\le\diam(\delta_V)$.
\end{itemize}
Thus, when $r_h\ne s_h^\star$,
\[
 \sum_{V:\,\text{internal}} c_V(h)
 \le \delta_A(B,C)+
 \sum_{\substack{V\text{ is a proper descendant of }A\\V\text{ is internal},\ r_h\in V}}
 \diam(\delta_V)=\Pi(r_h,s_h^\star).
\]
When $r_h=s_h^\star$, we also have $\Pi(r_h,r_h)=0$. Summing over all requests gives
\begin{align*}
 \sum_{V:\,\text{internal}}\cost_{\delta_V}(M_V)
 &=\sum_{V:\,\text{internal}}\sum_{h=1}^n c_V(h)
 =\sum_{h=1}^n\sum_{V:\,\text{internal}} c_V(h)\\
 &\le\sum_{h=1}^n\Pi(r_h,s_h^\star).
\end{align*}

\paragraph{Applying Goal 1.}
Averaging both sides of \eqref{eq:telescope} over the partition tree $\mathcal T$, we obtain
\begin{align*}
 \E[\ALG]
 &=\E_{\mathcal T}\bigl[\E[\ALG\mid\mathcal T]\bigr]\\
 &\lesssim \E_{\mathcal T}\biggl[\sum_{V:\,\text{internal}}\cost_{\delta_V}(M_V)\biggr]\\
 &\le\sum_{h=1}^n\E_{\mathcal T}[\Pi(r_h,s_h^\star)]\\
 &\lesssim\frac{L^2}{(\ln L)^2}\sum_{h=1}^n d(r_h,s_h^\star)\\
 &=\frac{L^2}{(\ln L)^2}\OPT .
\end{align*}
The last inequality applies Goal~1, equation~\eqref{goal:tree}, to each optimal edge.
\end{pf}

\section{Ball Growth and Site Weights}\label{sec:growth}

\subsection{Measuring ball growth by distance ranks}
To choose the partition scales in Section~\ref{sec:tree}, we measure how balls grow around each $x\in S$.

For $x\in S$ and $r\ge0$, write the closed ball in $S$ centered at $x$ with radius $r$ as
\[
 \ball(x,r)=\{y\in S:d(x,y)\le r\}.
\]
Order the distances from $x$ to the points of $S$ as $0=d_1(x)<d_2(x)\le\cdots\le d_m(x)$. For $0<u<v$, comparing the cardinalities of the balls of radii $u$ and $v$ gives
\begin{equation}\label{eq:rank}
 \ln\frac{|\ball(x,v)|}{|\ball(x,u)|}
 =\sum_{\ell:\,u<d_\ell(x)\le v}\ln\frac{\ell}{\ell-1}.
\end{equation}
Indeed, for each rank $\ell$, the conditions $d_\ell(x)\le r$ and $\ell\le|\ball(x,r)|$ are equivalent. Thus the right-hand side of \eqref{eq:rank} telescopes to
\[
 \sum_{\ell=|\ball(x,u)|+1}^{|\ball(x,v)|}
 \bigl(\ln\ell-\ln(\ell-1)\bigr)
 =\ln|\ball(x,v)|-\ln|\ball(x,u)|.
\]

A small change in the center $x$ can cause many distances near $u$ or $v$ to cross a boundary at once. To smooth the contribution of each rank, we replace the indicator $\ind{u<d_\ell(x)\le v}$ of membership of $d_\ell(x)$ in $(u,v]$ by a continuous function of distance. We refer to the length $2^{-j}$ as scale~$j$. To make the contribution largest at $d_\ell(x)=2^{-j}$, set
\[
 \psi(v)=\min\{v^{11/10},v^{-1/2}\}\quad(v>0)
\]
and, for each $j\in\mathbb Z$, define the \emph{ball growth} $g_j(x)$ and the \emph{workload} $a_j(x)$ by
\[
 g_j(x)=\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}\cdot\psi(2^jd_\ell(x)),\qquad
 a_j(x)=\sqrt{1+\frac{g_j(x)}{\sqrt L}}.
\]
The term workload comes from the scheduling problem in Section~\ref{sec:schedule}.

Since $0\le\psi(v)\le1$, the ball growth $g_j(x)$ satisfies
\[
 0\le g_j(x)\le\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}=\ln m=L.
\]

\begin{lemma}\label{lem:growth}
For all $x,y\in S$,
\begin{equation}\label{eq:growth}
 \sum_{j\in\mathbb Z}g_j(x)\le6L,\qquad
 \sum_{j\in\mathbb Z}2^{-j}|a_j(x)-a_j(y)|\lesssim\sqrt L\,d(x,y).
\end{equation}
Furthermore, for $0<\tau\le1$,
\begin{equation}\label{eq:ratio}
 \ln\frac{|\ball(x,8\cdot2^{-j})|}{|\ball(x,\tau 2^{-j}/4)|}
 \lesssim \tau^{-11/10}g_j(x).
\end{equation}
\end{lemma}
\begin{pf}{Lemma~\ref{lem:growth}}
\textbf{Total growth.}
Fix a distance $v>0$. Sum over the indices with $2^jv\le1$ in decreasing order of $j$ and over those with $2^jv>1$ in increasing order. This yields
\begin{align*}
 \sum_j\psi(2^jv)
 &=\sum_{j:\,2^jv\le1}(2^jv)^{11/10}+\sum_{j:\,2^jv>1}(2^jv)^{-1/2}\\
 &\le\sum_{i\ge0}2^{-11i/10}+\sum_{i\ge0}2^{-i/2}
 =\frac1{1-2^{-11/10}}+\frac1{1-2^{-1/2}}<6 .
\end{align*}
It follows that
\begin{align*}
 \sum_jg_j(x)
 &=\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}\sum_j\psi(2^jd_\ell(x))\\
 &\le 6\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}=6\ln m=6L.
\end{align*}

\paragraph{Ratio of ball cardinalities.}
For $\tau/4<v\le8$ we have
$\psi(v)\ge\min\{(\tau/4)^{11/10},8^{-1/2}\}\ge(\tau/4)^{11/10}$. Hence
\begin{align*}
 g_j(x)
 &\ge\sum_{\ell:\,\tau/4<2^jd_\ell(x)\le8}
       \ln\frac{\ell}{\ell-1}\cdot\psi(2^jd_\ell(x))\\
 &\ge(\tau/4)^{11/10}\sum_{\ell:\,\tau/4<2^jd_\ell(x)\le8}\ln\frac{\ell}{\ell-1}\\
 &=(\tau/4)^{11/10}\ln\frac{|\ball(x,8\cdot2^{-j})|}{|\ball(x,\tau 2^{-j}/4)|}.
\end{align*}
The last equality follows from \eqref{eq:rank}. Dividing by $(\tau/4)^{11/10}$ gives \eqref{eq:ratio}.

\paragraph{How the workload changes with the center.}
The $\ell$ points closest to $x$ all lie within distance $d_\ell(x)+d(x,y)$ of $y$. Thus
\[
 d_\ell(y)\le d_\ell(x)+d(x,y),\qquad
 d_\ell(x)\le d_\ell(y)+d(x,y),\qquad
 |d_\ell(x)-d_\ell(y)|\le d(x,y).
\]
We sum the variation for a single rank over all scales. For almost every $t>0$,
\begin{align*}
 \sum_j|\psi'(2^jt)|
 &=\frac{11}{10}\sum_{j:\,2^jt<1}(2^jt)^{1/10}
  +\frac12\sum_{j:\,2^jt>1}(2^jt)^{-3/2}\\
 &\le\frac{11/10}{1-2^{-1/10}}+\frac{1/2}{1-2^{-3/2}}\lesssim1 .
\end{align*}
Hence, for $0<u\le v$,
\begin{align*}
 \sum_j2^{-j}|\psi(2^ju)-\psi(2^jv)|
 &\le\sum_j2^{-j}\int_u^v2^j|\psi'(2^jt)|\,dt\\
 &=\int_u^v\sum_j|\psi'(2^jt)|\,dt\lesssim v-u .
\end{align*}
For each $\ell\ge2$, set $u=\min\{d_\ell(x),d_\ell(y)\}$ and $v=\max\{d_\ell(x),d_\ell(y)\}$. Then
\begin{align*}
 &\sum_j2^{-j}|g_j(x)-g_j(y)|\\
 &\quad\le\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}
 \sum_j2^{-j}|\psi(2^jd_\ell(x))-\psi(2^jd_\ell(y))|\\
 &\quad\lesssim\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}|d_\ell(x)-d_\ell(y)|\\
 &\quad\le(\ln m)d(x,y)=L\,d(x,y).
\end{align*}
Finally, using $a_j(x),a_j(y)\ge1$, we obtain
\begin{align*}
 \sum_j2^{-j}|a_j(x)-a_j(y)|
 &=\sum_j2^{-j}\frac{|g_j(x)-g_j(y)|}{\sqrt L\,(a_j(x)+a_j(y))}\\
 &\le\frac1{2\sqrt L}\sum_j2^{-j}|g_j(x)-g_j(y)|
 \lesssim\sqrt L\,d(x,y).
\end{align*}
\end{pf}

\subsection{Weights that exclude nearby points}
Fix a scale $j$. For each $x\in S$, we define a weight $w_j(x)$ that excludes contributions from points within distance $2^{-j}/128$ of $x$. In the definition of ball growth $g_j(x)$, we replace $\psi$ by a function $\varphi^2$ that vanishes for $v\le1/128$. Specifically, set
\begin{align*}
 \varphi(v)&=\min\{(v-1/128)_+,v^{-1/4}\}\qquad(v>0),\\
 w_j(x)&=\sqrt{\sqrt L+\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}\cdot\varphi(2^jd_\ell(x))^2}.
\end{align*}
For $0<v\le1$ we have $\varphi(v)^2\le v^2\le v^{11/10}$, and for $v>1$ we have $\varphi(v)^2\le v^{-1/2}$. Thus $\varphi(v)^2\le\psi(v)$. By the definitions of the ball growth $g_j(x)$ and workload $a_j(x)$,
\[
 \sqrt L\le w_j(x)^2\le\sqrt L+g_j(x)=\sqrt L\,a_j(x)^2 .
\]
Taking square roots yields
\begin{equation}\label{eq:w}
 L^{1/4}\le w_j(x)\le L^{1/4}a_j(x).
\end{equation}

\begin{lemma}\label{lem:wlip}
If $d(x,y)\le 2^{-j}$, then
\[
 2^{-j}|w_j(x)-w_j(y)|\lesssim L^{1/4}(a_j(x)+a_j(y))d(x,y).
\]
\end{lemma}
\begin{pf}{Lemma~\ref{lem:wlip}}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{5pt}
\textbf{Variation of $\varphi$.}
We first show that whenever $u,v>0$ and $|u-v|\le1$,
\begin{equation}\label{eq:phi-change}
 |\varphi(u)-\varphi(v)|^2\lesssim |u-v|^2\bigl(\psi(u)+\psi(v)\bigr).
\end{equation}
By symmetry in $u,v$ we may assume $u\le v$.

Denote the positive solution of $t-1/128=t^{-1/4}$ by $v'$. The left-hand side increases strictly to infinity and the right-hand side decreases strictly. At $t=1$ the left-hand side is smaller, so the solution is unique and $v'>1$. Thus
\[
 \varphi'(t)=
 \begin{cases}
  0 & (0<t<1/128),\\
  1 & (1/128<t<v'),\\
  -\tfrac14 t^{-5/4} & (t>v').
 \end{cases}
\]
At each point of differentiability with $u\le t\le v$ we claim that $|\varphi'(t)|^2\lesssim\psi(v)$. For $t<1/128$ we have $\varphi'(t)=0$. If $1/128<t<v'$, then $1/128<t\le v\le t+1<v'+1$, so
\[
 \psi(v)\ge\min\{(1/128)^{11/10},(v'+1)^{-1/2}\}>0 .
\]
The right-hand side is a positive absolute constant, giving $|\varphi'(t)|^2=1\lesssim\psi(v)$. For $t>v'$, we have $1<t\le v\le t+1\le2t$, so
\[
 |\varphi'(t)|^2=\tfrac1{16}t^{-5/2}
 \le\tfrac1{16}t^{-1/2}\le\tfrac{\sqrt2}{16}v^{-1/2}
 =\tfrac{\sqrt2}{16}\psi(v).
\]
Since $\varphi$ is continuous and piecewise smooth,
\[
 |\varphi(u)-\varphi(v)|^2
 \le\left(\int_u^v|\varphi'(t)|\,dt\right)^2
 \lesssim (v-u)^2\psi(v)
 \le(v-u)^2\bigl(\psi(u)+\psi(v)\bigr).
\]
\noindent\textbf{Variation of the weight $w_j$.}
The weight $w_j(x)$ is the Euclidean norm of the vector
\[
 \left(L^{1/4},\ \left(\sqrt{\ln\frac{\ell}{\ell-1}}\,\varphi(2^jd_\ell(x))\right)_{\ell=2}^m\right).
\]
Expressing $w_j(y)$ in the same way and applying the reverse triangle inequality gives
\[
 |w_j(x)-w_j(y)|^2
 \le\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}
 \bigl|\varphi(2^jd_\ell(x))-\varphi(2^jd_\ell(y))\bigr|^2 .
\]
For each $\ell=2,\ldots,m$, we have $2^jd_\ell(x),2^jd_\ell(y)>0$. The bound $|d_\ell(x)-d_\ell(y)|\le d(x,y)$ from the proof of Lemma~\ref{lem:growth} and the assumption $d(x,y)\le2^{-j}$ imply
\[
 |2^jd_\ell(x)-2^jd_\ell(y)|
 =2^j|d_\ell(x)-d_\ell(y)|\le2^jd(x,y)\le1 .
\]
Thus, applying \eqref{eq:phi-change} term by term with $u=2^jd_\ell(x),\,v=2^jd_\ell(y)$ gives
\begin{align*}
 &|w_j(x)-w_j(y)|^2\\
 &\quad\lesssim\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}
 \bigl(2^j|d_\ell(x)-d_\ell(y)|\bigr)^2
 \bigl(\psi(2^jd_\ell(x))+\psi(2^jd_\ell(y))\bigr)\\
 &\quad\le(2^jd(x,y))^2\sum_{\ell=2}^m\ln\frac{\ell}{\ell-1}
 \bigl(\psi(2^jd_\ell(x))+\psi(2^jd_\ell(y))\bigr)\\
 &\quad=(2^jd(x,y))^2(g_j(x)+g_j(y))\\
 &\quad\le(2^jd(x,y))^2\sqrt L\,(a_j(x)^2+a_j(y)^2).
\end{align*}
The last step uses the definition of the workloads $a_j(x),a_j(y)$. Taking square roots and multiplying by $2^{-j}$ gives
\[
 2^{-j}|w_j(x)-w_j(y)|
 \lesssim L^{1/4}d(x,y)\sqrt{a_j(x)^2+a_j(y)^2}
 \le L^{1/4}d(x,y)(a_j(x)+a_j(y)).\qedhere
\]
\end{pf}

\paragraph{A sum over separated points.}
Choose a separated subset $\mathcal Z$ of $S$. We call each point $z$ in $\mathcal Z$ a \emph{center}. In Section~\ref{sec:price} we assign each center $z$ a threshold that depends on its weight $w_j(z)$ and its distance $d(x,z)$ from a point $x$. The next lemma bounds the sum, over the centers, of the probabilities that a rate-$1$ exponential random variable exceeds the corresponding threshold.

\begin{lemma}\label{lem:packing}
Suppose that distinct $z,z'\in\mathcal Z$ satisfy $d(z,z')>2^{-j}/8$. If $K\ge8\sqrt2\,(128/3)^2$, then for every $x\in S$,
\[
 \sum_{z\in\mathcal Z}\exp\left(-\frac K8 w_j(z)^2\sqrt{1+2^jd(x,z)}\right)
 \lesssim \exp(-\Omega(\sqrt L)).
\]
\end{lemma}
\begin{pf}{Lemma~\ref{lem:packing}}
Fix $x\in S$ and group the centers by their distance from $x$ as follows.
\[
 \begin{aligned}
 \mathcal Z(1)&=\{z\in\mathcal Z:2^jd(x,z)\le1\},\\
 \mathcal Z(P)&=\{z\in\mathcal Z:P/2<2^jd(x,z)\le P\}\qquad(P=2,4,8,\ldots)
 \end{aligned}
\]
Fix $P$ such that $\mathcal Z(P)\ne\varnothing$ and set
\[
 V_z=\ball(z,2^{-j}/32),\qquad V(P)=\bigcup_{z\in\mathcal Z(P)}V_z.
\]
For distinct $z,z'\in\mathcal Z(P)$, the separation $d(z,z')>2^{-j}/8$ implies $V_z\cap V_{z'}=\varnothing$. Also, for $z,z'\in\mathcal Z(P)$ and $y\in V_{z'}$,
\[
 d(z,y)\le d(z,x)+d(x,z')+d(z',y)\le(2P+1/32)2^{-j}
\]
so $V(P)\subseteq\ball(z,4P2^{-j})$. For $1/32\le v\le4P$,
\[
 \varphi(v)^2\ge\min\{(3/128)^2,(4P)^{-1/2}\}
 \ge (3/128)^2 P^{-1/2}.
\]
Consequently,
\begin{align*}
 w_j(z)^2-\sqrt L
 &\ge\sum_{\ell:\,1/32<2^jd_\ell(z)\le4P}\ln\frac{\ell}{\ell-1}\cdot\varphi(2^jd_\ell(z))^2\\
 &\ge\frac{(3/128)^2}{\sqrt P}\ln\frac{|\ball(z,4P2^{-j})|}{|V_z|}\\
 &\ge\frac{(3/128)^2}{\sqrt P}\ln\frac{|V(P)|}{|V_z|}.
\end{align*}
The second inequality uses the lower bound on $\varphi(v)^2$ and identity~\eqref{eq:rank}. The last follows from $V(P)\subseteq\ball(z,4P2^{-j})$.

\paragraph{The choice of $K$ in Lemma~\ref{lem:packing}.}
For $z\in\mathcal Z(P)$ we have $1+2^jd(x,z)\ge P/2$, so
\begin{align*}
 \frac K8 w_j(z)^2\sqrt{1+2^jd(x,z)}
 &\ge\frac K8 w_j(z)^2\sqrt{P/2}\\
 &\ge\frac K{8\sqrt2}\sqrt{LP}
 +\frac K{8\sqrt2}\left(\frac3{128}\right)^2\ln\frac{|V(P)|}{|V_z|}.
\end{align*}
To bound the contribution of each center $z$ by $e^{-\sqrt{LP}}|V_z|/|V(P)|$, it suffices that the coefficients of $\sqrt{LP}$ and of the logarithmic term are both at least $1$. Indeed, our assumption $K\ge8\sqrt2\,(128/3)^2$ gives
\[
 \frac K{8\sqrt2}\ge\frac K{8\sqrt2}\left(\frac3{128}\right)^2\ge1 .
\]
Since $V_z\subseteq V(P)$, the logarithmic term is nonnegative. Hence
\[
 \exp\left(-\frac K8 w_j(z)^2\sqrt{1+2^jd(x,z)}\right)
 \le\exp\left(-\sqrt{LP}-\ln\frac{|V(P)|}{|V_z|}\right)
 =e^{-\sqrt{LP}}\frac{|V_z|}{|V(P)|}.
\]
It follows that
\begin{align*}
 &\sum_{z\in\mathcal Z(P)}\exp\left(-\frac K8 w_j(z)^2\sqrt{1+2^jd(x,z)}\right)\\
 &\qquad\le e^{-\sqrt{LP}}\sum_{z\in\mathcal Z(P)}\frac{|V_z|}{|V(P)|}
 =e^{-\sqrt{LP}}.
\end{align*}
The equality holds because $(V_z)_{z\in\mathcal Z(P)}$ partitions $V(P)$. Finally we sum over $P=2^i$. Using $2^{i/2}\ge1+i(\sqrt2-1)$, we obtain
\[
 \sum_{i\ge0}e^{-\sqrt L\,2^{i/2}}
 \le e^{-\sqrt L}\sum_{i\ge0}e^{-i(\sqrt2-1)\sqrt L}
 \lesssim e^{-\sqrt L}.\qedhere
\]
\end{pf}

\section{Stable Online Scheduling}\label{sec:schedule}

To choose the scales used in the partition tree, we study a separate online scheduling problem. At each point $x$, we group the sequence of workloads $a_j(x)$ into consecutive intervals called days. If a day ends at index $j$, we partition at scale $2^{-j}$.

\subsection{Problem and guarantees}
\paragraph{Input and online decisions.}
Jobs $1,2,\ldots$ are processed in order. Job $j$ has workload $a_j$. Given a known parameter $N\ge1$, we assume that the input sequence $a=(a_j)_{j\ge1}$ satisfies
\[
 a_j\ge1\quad(j\ge1),\qquad \sum_{j\ge1}(a_j^2-1)\le N .
\]
Upon receiving $a_j$ and before learning $a_{j+1}$, the online rule chooses a processing speed $\nu_j>0$ and decides whether job $j$ ends the day.

A day has length $1$. Processing job $j$ at speed $\nu_j$ takes time $a_j/\nu_j$. The jobs processed in one day form a finite interval $I$ of consecutive indices. The total processing time must fit within the day, so for each such interval $I$ we require
\begin{equation}\label{eq:time}
 \sum_{\ell\in I}\frac{a_\ell}{\nu_\ell}\le1.
\end{equation}

\paragraph{Expected cost per job.}
We charge the square of the maximum speed attained during a day to the last job of that day alone. For $j\in I$, let $\chi_j$ indicate whether job $j$ ends the day, and let $\cost(j)$ denote the cost of job $j$. Specifically, set
\[
 \chi_j=\ind{j=\max I},\qquad
 \cost(j)=\chi_j\left(\max_{\ell\in I}\nu_\ell\right)^2.
\]
We want a small expected cost for every job on every input. Our objective is therefore to minimize
\[
 \sup_a\sup_{j\ge1}\E_\omega[\cost(j)].
\]
Write $\omega$ for the random sequence used by the online rule. Throughout this section, $\E_\omega$ and $\Pr_\omega$ denote expectation and probability over $\omega$ for a fixed input $a$ and job $j$. When comparing two inputs $a,b$, we fix both.

Grouping many jobs into each day and randomizing the day boundaries can make any given job $j$ unlikely to end a day. On the other hand, the time constraint \eqref{eq:time} gives
\[
 \sum_{\ell\in I} a_\ell
 =\sum_{\ell\in I}\nu_\ell\frac{a_\ell}{\nu_\ell}
 \le\left(\max_{\ell\in I}\nu_\ell\right)\sum_{\ell\in I}\frac{a_\ell}{\nu_\ell}
 \le\max_{\ell\in I}\nu_\ell .
\]
Thus, the more work we pack into a day, the larger the lower bound on the cost charged to its last job.

\paragraph{Stability.}
For input $a$ and random sequence $\omega$, write the output of the online rule $\Schedule$ as
\[
 \Schedule(a;\omega)=((\chi_j,\nu_j))_{j\ge1}.
\]
We run the rule on two inputs $a,b$ with the same random sequence $\omega$. The outputs differ if even one day boundary or speed differs. We measure the distance between the inputs by $\|a-b\|_1=\sum_{j\ge1}|a_j-b_j|$. For $1\le\Gamma\le N$, we impose the following condition for all pairs $a,b$.
\begin{equation}\label{eq:stable}
 \Pr_\omega[\Schedule(a;\omega)\ne\Schedule(b;\omega)]
 \le \frac{\|a-b\|_1}{\Gamma}
\end{equation}
A rule satisfying this condition is called \emph{$\Gamma$-stable}.

\paragraph{Related problems.}
Grouping jobs in order is also a feature of online list batching~\cite{bein}, and choosing processing speeds is central to speed scaling~\cite{yds}. The former minimizes the sum of completion times and the latter the integral of power consumption over time. Another related problem partitions a sequence subject to a capacity constraint and charges each interval its maximum value~\cite{jin}. There, the weights and values are given and the objective is to minimize the sum of interval costs. Here the speed $\nu_j$ is itself a decision variable, and we bound the expected cost $\E_\omega[\cost(j)]$ of each job separately. For stability of algorithms under shared randomness, see also~\cite{ky}.

\paragraph{Two simple rules.}
How much can randomization reduce the expected cost of each job? We first determine the optimal deterministic bound. We then ask whether randomly shifting the day boundaries improves this bound by making each job less likely to end a day.

\paragraph{One job per day.}
Process one job per day at speed $\nu_j=\sqrt{N+1}$. The input condition gives $a_j^2\le N+1$. Thus $a_j/\nu_j\le1$, and each job costs $\cost(j)=N+1$.

This is optimal among deterministic rules. Take $a_1=\sqrt{N+1}$ and $a_j=1\ (j\ge2)$. A deterministic rule fixes the interval $I$ processed on the first day. Finishing job $1$ on that day requires $\nu_1\ge a_1$, so the last job of that day incurs cost
\[
 \cost(\max I)=\left(\max_{\ell\in I}\nu_\ell\right)^2
 \ge \nu_1^2\ge a_1^2=N+1.
\]

\paragraph{Randomizing the number of jobs on the first day.}
Fix a positive integer $q$. Choose the number of jobs on the first day uniformly from $1,\ldots,q$ and process $q$ jobs on each subsequent day. Job $j$ ends a day precisely when the number of jobs on the first day is congruent to $j$ modulo $q$. Thus, for every job $j$ we have $\Pr_\omega[\chi_j=1]=1/q$.

At a common speed, the processing time for a day is the total workload divided by that speed. To keep this time at most $1$, we bound the total workload of any day $I$ as follows.
\[
 \left(\sum_{\ell\in I}a_\ell\right)^2
 \le |I|\sum_{\ell\in I}a_\ell^2
 =|I|\left(|I|+\sum_{\ell\in I}(a_\ell^2-1)\right)
 \le q(q+N).
\]
The first inequality is Cauchy--Schwarz. The last uses the input condition and $|I|\le q$. Setting the speed of every job to $\nu_j=\sqrt{q(q+N)}$ gives, on each day,
\[
 \sum_{\ell\in I}\frac{a_\ell}{\nu_\ell}
 =\frac{\sum_{\ell\in I}a_\ell}{\sqrt{q(q+N)}}
 \le\frac{\sqrt{q(q+N)}}{\sqrt{q(q+N)}}=1
\]
so the time constraint \eqref{eq:time} holds.

If job $j$ ends a day, it costs $\nu_j^2=q(q+N)$. Hence
\[
 \E_\omega[\cost(j)]=q(q+N)\Pr_\omega[\chi_j=1]=q(q+N)\cdot\frac1q=N+q .
\]
As $q$ increases, a job is less likely to incur a charge, but the charge increases. This rule therefore fails to improve on the deterministic optimum $N+1$.

\paragraph{Main result of this section.}
For a fixed random sequence $\omega$, both rules choose the same boundaries and speeds on every input. Thus for any $1\le\Gamma\le N$ they are $\Gamma$-stable. By adapting both boundaries and speeds to the workloads, we obtain an $N^{9/10}$-stable rule with expected cost $o(N)$ per job.

\begin{theorem}[Stability and expected cost]\label{th:schedule}
For all sufficiently large $N$, there exists a randomized online rule that is $N^{9/10}$-stable and satisfies
\[
 \sup_a\sup_{j\ge1}\E_\omega[\cost(j)]\lesssim \frac{N}{(\ln N)^2}.
\]
\end{theorem}

\subsection{Partitioning the job sequence into days and stages}\label{sub:stage}
To achieve the guarantees of Theorem~\ref{th:schedule}, the rule $\Schedule$ partitions the same sequence of jobs in two ways, into \emph{days} and into \emph{stages}.
\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{Days.} The jobs processed in a day form one interval. We set $\chi_j=1$ for its last job $j$ and charge the entire cost of the day to that job.
\item \textbf{Stages.} A stage is a maximal interval of jobs processed at a constant speed. We number stages starting at $0$ and increase the speed at every transition. Write $i_j$ for the stage containing job $j$ and $\nu(i)$ for the speed in stage $i$. Thus $\nu_j=\nu(i_j)$.
\end{itemize}
A day spans several stages if the speed increases during that day. Conversely, a stage spans several days if the speed stays the same across a day boundary.

\paragraph{Why use two partitions?}
Let $I$ be the interval of jobs processed on the same day as job $j$. The time constraint \eqref{eq:time} implies $a_j/\nu_j\le1$. Thus the cost $\cost(j)$ of job $j$ satisfies
\[
 \cost(j)=\chi_j\left(\max_{\ell\in I}\nu_\ell\right)^2
 \ge\chi_j\nu_j^2
 \ge\chi_j a_j^2.
\]
To achieve the expected cost bound of Theorem~\ref{th:schedule}, we therefore need
\[
 \Pr_\omega[\chi_j=1]
 \le \frac{\E_\omega[\cost(j)]}{a_j^2}
 \lesssim \frac{N}{a_j^2(\ln N)^2}.
\]

The larger the workload $a_j$, the smaller this upper bound. Accordingly, $\Schedule$ allows only small jobs to end a day. A run of large jobs can then prevent the day from ending. To keep the total processing time at most $1$, the rule ends the stage and increases the speed once enough work from large jobs has accumulated, even in the middle of a day.

\paragraph{Running totals for days and stages.}
The rule $\Schedule$ maintains two running totals, $\mathrm{sum}_{\mathrm{day}}$ to decide when to end a day and $\mathrm{sum}_{\mathrm{stage}}$ to decide when to end a stage. The first, $\mathrm{sum}_{\mathrm{day}}$, accumulates contributions from small jobs since the start of the day. The second, $\mathrm{sum}_{\mathrm{stage}}$, accumulates contributions from large jobs since the start of the stage.

In stage $i$ a threshold $\kappa_i>0$ distinguishes small jobs from large ones. For a threshold $\kappa$, split the workload $a_j$ into a contribution $u_\kappa(a_j)$ toward ending the day and a contribution $v_\kappa(a_j)$ toward ending the stage as follows.
\[
 (u_\kappa(a_j),v_\kappa(a_j))=
 \begin{cases}
 (a_j,0)          & a_j\le \kappa/2,\\
 (\kappa-a_j,2a_j-\kappa)   & \kappa/2<a_j<\kappa,\\
 (0,a_j)          & a_j\ge \kappa .
 \end{cases}
\]
If $a_j\le\kappa/2$, all the work goes to $u_\kappa(a_j)$. If $a_j\ge\kappa$, all of it goes to $v_\kappa(a_j)$. Between these cases we interpolate linearly. In all cases $u_\kappa(a_j)+v_\kappa(a_j)=a_j$. The slopes on the three intervals show that $u_\kappa$ is $1$-Lipschitz and $v_\kappa$ is $2$-Lipschitz.

Each stage $i$ has a normalizing constant $D_i>0$. For job $j$, the increments to $\mathrm{sum}_{\mathrm{day}},\mathrm{sum}_{\mathrm{stage}}$ are denoted by $p_j,q_j$. We split the workload at threshold $\kappa_{i_j}$ and divide each part by $D_{i_j}$, giving
\[
 p_j=\frac{u_{\kappa_{i_j}}(a_j)}{D_{i_j}},\qquad
 q_j=\frac{v_{\kappa_{i_j}}(a_j)}{D_{i_j}} .
\]
Thus $p_j+q_j=a_j/D_{i_j}$.

For job $j$, let $t$ be the first job of its day and let $s$ be the first job of stage $i_j$. Immediately before job $j$, the running totals are
\[
 \mathrm{sum}_{\mathrm{day}}=\sum_{\ell=t}^{j-1}p_\ell,\qquad
 \mathrm{sum}_{\mathrm{stage}}=\sum_{\ell=s}^{j-1}q_\ell.
\]
If the stage changes within a day, $\mathrm{sum}_{\mathrm{day}}$ carries over to the new stage. Likewise, if the day changes within a stage, $\mathrm{sum}_{\mathrm{stage}}$ carries over to the new day.

\Needspace{10\baselineskip}
\paragraph{The algorithm $\Schedule$.}
Before seeing any jobs, choose $\kappa_i,D_i,\nu(i)$ for each stage as described at the end of Section~\ref{sub:stage}. Initialize $i_1=0$ and $\mathrm{sum}_{\mathrm{day}}=\mathrm{sum}_{\mathrm{stage}}=0$.

Both decisions use the same \emph{stopping rule}. It takes the values of a running total before and after an increment. It returns \emph{stop} to end the interval at the current job and \emph{continue} to include the next job in the same interval.

Upon receiving workload $a_j$, perform the following steps.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item \textbf{Process job $j$.} Use speed $\nu_j=\nu(i_j)$ for job $j$. With the parameters $\kappa_{i_j},D_{i_j}$ of stage $i_j$, compute the increments $p_j,q_j$.
\item \textbf{Decide whether to end the day.} Apply the stopping rule to $(\mathrm{sum}_{\mathrm{day}},\mathrm{sum}_{\mathrm{day}}+p_j)$ and update
\[
 (\chi_j,\mathrm{sum}_{\mathrm{day}})\gets
 \begin{cases}
 (1,0)     & \text{stop (start a new day)},\\
 (0,\mathrm{sum}_{\mathrm{day}}+p_j) & \text{continue (same day)}
 \end{cases}.
\]

\item \textbf{Decide whether to end the stage.} Regardless of the outcome in Step~$2$, apply the stopping rule to $(\mathrm{sum}_{\mathrm{stage}},\mathrm{sum}_{\mathrm{stage}}+q_j)$ and update
\[
 (i_{j+1},\mathrm{sum}_{\mathrm{stage}})\gets
 \begin{cases}
 (i_j+1,0) & \text{stop (increase the speed)},\\
 (i_j,\mathrm{sum}_{\mathrm{stage}}+q_j) & \text{continue (same speed)}
 \end{cases}.
\]

\item For job $j$, output $(\chi_j,\nu_j)$.
\end{enumerate}

\paragraph{Stopping rule for both decisions.}
Given the running total $x$ before the increment and $y$ after it, proceed as follows.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item On every call, draw a fresh uniform random variable $U$ on $[0,1)$, independently of all previous draws.
\item If $y\le1$, return \emph{continue}.
\item If $y\ge2$, return \emph{stop}.
\item If $1<y<2$, set the stopping probability to
\begin{equation}\label{eq:hazard}
 1-\left(\frac{2-y}{2-\max\{1,x\}}\right)^2.
\end{equation}
Return \emph{stop} if $U$ is less than this probability and \emph{continue} otherwise.
\end{enumerate}

\paragraph{Choosing the stage parameters.}
During initialization, $\Schedule$ chooses the thresholds $\kappa_i$, normalizing constants $D_i$, and speeds $\nu(i)$ as follows.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Let $\mathcal H$ consist of all integer powers of $2$ in $[N^{1/15},N^{3/40}]$. Let $k$ be the largest integer satisfying $2^k-1\le|\mathcal H|$.
\item For $i=0,\ldots,k-1$ in order, take the $2^{k-1-i}$ largest unused elements of $\mathcal H$ to form $\mathcal H_i$.
\item For each stage $i$, independently draw $\kappa_i$ uniformly from $\mathcal H_i$ and set
\[
 D_i=\frac{1024N}{|\mathcal H_i|\kappa_i},\qquad
 \nu(i)=10(i+1)^2D_i.
\]
\end{enumerate}
At every stage transition, $\kappa_i$ decreases while $D_i$ and $\nu(i)$ increase. We show in Lemma~\ref{lem:stage} that the $k$ stages suffice for all jobs, i.e., that $i_j\le k-1$ for every $j$.

\subsection{The stopping time under repeated applications of the rule}\label{sub:stop}
Starting with a running total of $0$, apply the stopping rule of Section~\ref{sub:stage} repeatedly until it stops. We bound the probability of stopping for the first time at a given step and the probability that changing the increments changes the stopping time.

\paragraph{Stopping time.}
Fix a sequence $z=(z_1,z_2,\ldots)$ of nonnegative reals. At step $j$ we add the \emph{increment} $z_j$ to the running total. The \emph{stopping time} $T$ counts the additions made up to and including the first stop. It is determined as follows.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Initialize the running total to $0$ and start with $j=1$.
\item Add $z_j$ to the total. Denote the values before and after the addition by
\[
 z_{<j}=\sum_{\ell=1}^{j-1}z_\ell,\qquad z_{\le j}=z_{<j}+z_j
\]
and pass them to the stopping rule in this order.
\item If the rule stops, set $T=j$ and terminate. Otherwise increase $j$ by $1$ and return to Step~$2$.
\end{enumerate}
Set $T=\infty$ if the rule never stops.

\paragraph{Comparing two increment sequences.}
Run the same procedure on a second increment sequence $z'=(z'_1,z'_2,\ldots)$ and denote its stopping time by $T'$. Write $U_j$ for the uniform random variable used at step $j$. At each step $j$ the two runs use the same $U_j$.

Fix a positive integer $b$. The decisions differ by step $b$ precisely when one run stops by step $b$ and the other continues at that step. Denote this event by
\[
 \{T\ne T',\ \min(T,T')\le b\}.
\]

\begin{lemma}[Distribution and stability of the stopping time]\label{lem:stop}
For every nonnegative increment sequence $z$ and every $j\ge1$,
\[
 \Pr[T=j]\le 2z_j .
\]
Moreover, for any two nonnegative increment sequences $z,z'$ and any positive integer $b$,
\[
 \Pr[T\ne T',\ \min(T,T')\le b]\le8\sum_{j=1}^b|z_j-z'_j|.
\]
The probabilities are over the uniform random variables $(U_j)_{j\ge1}$ for fixed increment sequences.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:stop}}
Fix $z$. We first bound the probability of stopping for the first time at step $j$.
Let $\Delta_j$ be the length of the portion of $(1,2]$ traversed by the increment at step $j$, and let $R_j$ be the length still to be traversed just before that step. Thus
\[
 \Delta_j=\bigl|(z_{<j},z_{\le j}]\cap(1,2]\bigr|,\qquad
 R_j=1-\sum_{\ell<j}\Delta_\ell .
\]
We have $R_1=1$ and $R_{j+1}=R_j-\Delta_j$.

We prove by induction that the probability of reaching step $j$ is $\Pr[T\ge j]=R_j^2$. We always reach step $1$, so $\Pr[T\ge1]=1=R_1^2$.
Assume $\Pr[T\ge j]=R_j^2$. If $R_j=0$, then $R_{j+1}=0$ and $\Pr[T\ge j+1]=0$.

If $R_j>0$, write $x=z_{<j}<2$ and $y=z_{\le j}$. Then
\[
 R_j=2-\max\{1,x\},\qquad
 R_{j+1}=
 \begin{cases}
 1 & y\le1,\\
 2-y & 1<y<2,\\
 0 & y\ge2 .
 \end{cases}
\]
By the three cases of the stopping rule and \eqref{eq:hazard}, the conditional probability of continuing at this step is
\[
 \Pr[T\ge j+1\mid T\ge j]
 =\left(\frac{R_{j+1}}{R_j}\right)^2
 =\left(1-\frac{\Delta_j}{R_j}\right)^2.
\]
Consequently,
\begin{align*}
 \Pr[T\ge j+1]
 &=\Pr[T\ge j]\Pr[T\ge j+1\mid T\ge j]\\
 &=R_j^2\left(\frac{R_{j+1}}{R_j}\right)^2
 =R_{j+1}^2 .
\end{align*}
This proves $\Pr[T\ge j]=R_j^2$ for all $j\ge1$. Therefore
\begin{align*}
 \Pr[T=j]
 &=\Pr[T\ge j]-\Pr[T\ge j+1]\\
 &=R_j^2-(R_j-\Delta_j)^2\\
 &=2R_j\Delta_j-\Delta_j^2\\
 &\le 2\Delta_j\le 2z_j .
\end{align*}
The last line uses $R_j\le1$ and $\Delta_j\le z_j$.

\paragraph{Probability of different decisions under shared randomness.}
For $z'$, define $\Delta'_j,R'_j$ analogously. The probability that both runs reach step $j$ satisfies
\begin{align*}
 \Pr[\min(T,T')\ge j]
 &\le\min\{\Pr[T\ge j],\Pr[T'\ge j]\}\\
 &=\min\{R_j^2,(R'_j)^2\}\le R_jR'_j.
\end{align*}
When both runs reach step $j$, their decisions differ if the shared $U_j$ falls between the two stopping probabilities. If the probability of reaching this step together is positive, independence of $U_j$ from the earlier draws gives
\begin{align*}
 &\Pr[\min(T,T')=j,\ T\ne T'\mid\min(T,T')\ge j]\\
 &\quad=\left|\left(1-\frac{\Delta_j}{R_j}\right)^2
              -\left(1-\frac{\Delta'_j}{R'_j}\right)^2\right|\\
 &\quad\le2\left|\frac{\Delta_j}{R_j}-\frac{\Delta'_j}{R'_j}\right|.
\end{align*}
The inequality uses $|x^2-y^2|\le2|x-y|$ for $0\le x,y\le1$. Multiplying by the probability of reaching this step together gives
\begin{align*}
 \Pr[\min(T,T')=j,\ T\ne T']
 &\le 2R_jR'_j\left|\frac{\Delta_j}{R_j}-\frac{\Delta'_j}{R'_j}\right|\\
 &=2|\Delta_jR'_j-\Delta'_jR_j|\\
 &=2|(\Delta_j-\Delta'_j)R'_j+\Delta'_j(R'_j-R_j)|\\
 &\le2|\Delta_j-\Delta'_j|R'_j+2\Delta'_j|R'_j-R_j|\\
 &\le2|\Delta_j-\Delta'_j|+2\Delta'_j\sum_{\ell<j}|\Delta_\ell-\Delta'_\ell|.
\end{align*}
This bound still holds if the probability of reaching the step together is zero, since the left-hand side then vanishes. Summing over $j\le b$ and interchanging the order of summation in the second term gives
\begin{align*}
 &\Pr[\min(T,T')\le b,\ T\ne T']\\
 &\quad\le 2\sum_{j\le b}|\Delta_j-\Delta'_j|
 +2\sum_{\ell<b}|\Delta_\ell-\Delta'_\ell|\sum_{\ell<j\le b}\Delta'_j\\
 &\quad\le4\sum_{j\le b}|\Delta_j-\Delta'_j|.
\end{align*}
The last step uses $\sum_{\ell<j\le b}\Delta'_j\le1$.

We bound the right-hand side in terms of the difference between $z,z'$. Write $v_+=\max\{v,0\}$ and, for $c\in\{1,2\}$, let $G_c(z)_j=(z_{\le j}-c)_+-(z_{<j}-c)_+$. This is the length of the portion of increment $z_j$ to the right of $c$. It is nondecreasing in every coordinate of $z$. Set $z^+_\ell=\max\{z_\ell,z'_\ell\}$ and $z^-_\ell=\min\{z_\ell,z'_\ell\}$. Then $G_c(z)_j,G_c(z')_j$ both lie between $G_c(z^-)_j$ and $G_c(z^+)_j$, so
\begin{align*}
 \sum_{j\le b}|G_c(z)_j-G_c(z')_j|
 &\le\sum_{j\le b}\bigl(G_c(z^+)_j-G_c(z^-)_j\bigr)\\
 &=((z^+)_{\le b}-c)_+-((z^-)_{\le b}-c)_+\\
 &\le (z^+)_{\le b}-(z^-)_{\le b}=\sum_{j\le b}|z_j-z'_j|.
\end{align*}
The first equality is a telescoping sum, and the next inequality uses that the positive-part function is $1$-Lipschitz. Since $\Delta_j=G_1(z)_j-G_2(z)_j$, we obtain
\begin{align*}
 \Pr[\min(T,T')\le b,\ T\ne T']
 &\le4\sum_{j\le b}|\Delta_j-\Delta'_j|\\
 &\le4\sum_{c=1}^2\sum_{j\le b}|G_c(z)_j-G_c(z')_j|\\
 &\le8\sum_{j\le b}|z_j-z'_j|.
\end{align*}
\end{pf}

\subsection{Stage probabilities and feasibility}
We first bound the normalizing constants $D_i$ and speeds $\nu(i)$. The candidate thresholds in $[N^{1/15},N^{3/40}]$ are the integer powers of $2$, so $|\mathcal H|\asymp\ln N$. Since $2^k-1\le|\mathcal H|<2^{k+1}-1$, we have $|\mathcal H_0|=2^{k-1}\asymp\ln N$ and $k=O(\log\log N)$. For consecutive stages,
\[
 \frac{D_{i+1}}{D_i}
 =\frac{|\mathcal H_i|\kappa_i}{|\mathcal H_{i+1}|\kappa_{i+1}}
 =2\frac{\kappa_i}{\kappa_{i+1}}\ge2 .
\]
Also, $N^{1/15}\le \kappa_i\le N^{3/40}$ implies
\[
 D_0\ge\frac{1024N^{37/40}}{|\mathcal H_0|}\gtrsim\frac{N^{37/40}}{\ln N},\qquad
 D_{k-1}\le\frac{1024N}{N^{1/15}}=1024N^{14/15}.
\]
Thus, for sufficiently large $N$,
\begin{equation}\label{eq:rangeD}
 D_0\ge\max\{128N^{9/10},\sqrt{N+1}\},\qquad
 \nu(k-1)\le10240 k^2N^{14/15}\le N^{19/20}.
\end{equation}
Indeed, $37/40>9/10$ and $14/15<19/20$, and we have $\nu(k-1)=10k^2D_{k-1}$.

\begin{lemma}\label{lem:stage}
For $0\le i<k$, let $A_i$ be the event that stage $i$ is reached. Then $\Pr[A_i]\le16^{-i}$. Every job $j$ satisfies $i_j\le k-1$. Each day consists of finitely many jobs and satisfies \eqref{eq:time}.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:stage}}
If $v_\kappa(a_j)>0$, then $\kappa<2a_j$, so $\sum_{\kappa\in\mathcal H:\,v_\kappa(a_j)>0}\kappa\le4a_j$. In this case $a_j>N^{1/15}/2$ also implies $a_j^2\le2(a_j^2-1)$. Using $v_\kappa(a_j)\le a_j$, we obtain
\begin{align*}
 \sum_{\kappa\in\mathcal H}\kappa\sum_j v_\kappa(a_j)
 &\le\sum_{j:\,a_j>N^{1/15}/2}a_j\sum_{\kappa\in\mathcal H:\,\kappa<2a_j}\kappa\\
 &\le4\sum_{j:\,a_j>N^{1/15}/2}a_j^2\\
 &\le8\sum_j(a_j^2-1)\le8N .
\end{align*}
For job $j$ to end stage $i$, the running total after adding $q_j$ must satisfy $\mathrm{sum}_{\mathrm{stage}}+q_j>1$. Thus
\[
 1<\sum_{j:\,i_j=i}q_j=\sum_{j:\,i_j=i}\frac{v_{\kappa_i}(a_j)}{D_i}
 \le\frac{|\mathcal H_i|}{1024N}\,\kappa_i\sum_j v_{\kappa_i}(a_j).
\]
By the preceding bound on the sum, the number of candidates that can satisfy this condition is at most
\[
 \left|\left\{\kappa\in\mathcal H_i : \kappa\sum_jv_\kappa(a_j)>\frac{1024N}{|\mathcal H_i|}\right\}\right|
 \le \frac{8N}{1024N/|\mathcal H_i|}=\frac{|\mathcal H_i|}{128}.
\]
The event $A_i$ depends only on draws for stages preceding $i$, and $\kappa_i$ is uniform on $\mathcal H_i$. Thus for $i<k-1$,
\[
 \Pr[A_{i+1}]\le\Pr[A_i]\,\frac{|\mathcal H_i|/128}{|\mathcal H_i|}
 =\frac{\Pr[A_i]}{128},\qquad
 \Pr[A_i]\le128^{-i}\Pr[A_0]=128^{-i}\le16^{-i}.
\]
Since $|\mathcal H_{k-1}|=1$, the number of candidates that can satisfy the condition in the last stage is $0$.

\paragraph{Processing time in a day.}
Let $I$ be any finite prefix of a day. For each job $j$, the lower bound on the normalizing constant $D_{i_j}$ in \eqref{eq:rangeD} gives
\[
 0\le p_j,q_j\le\frac{a_j}{D_{i_j}}
 \le\frac{\sqrt{N+1}}{D_0}\le1 .
\]
Both running totals $\mathrm{sum}_{\mathrm{day}},\mathrm{sum}_{\mathrm{stage}}$ are less than $2$ before an addition. Even including the final addition, the sum of the $p_j$ over a day and the sum of the $q_j$ over a stage are each at most $2+1=3$. Thus
\[
 \sum_{j\in I}p_j\le3,\qquad
 \sum_{\substack{j\in I\\i_j=i}}q_j\le3\quad(0\le i<k).
\]
Since $\mathrm{sum}_{\mathrm{day}}$ carries over across stage boundaries, the first bound applies once to the entire interval $I$. We apply the second to the intersection of $I$ with each stage. For job $j$, the definitions of the increments $p_j,q_j$ and speed $\nu(i_j)$ give the processing time
\[
 \frac{a_j}{\nu_j}
 =\frac{a_j}{10(i_j+1)^2D_{i_j}}
 =\frac{p_j+q_j}{10(i_j+1)^2}.
\]
Consequently,
\begin{align*}
 \sum_{j\in I}\frac{a_j}{\nu_j}
 &=\sum_{j\in I}\frac{p_j}{10(i_j+1)^2}
   +\sum_{i=0}^{k-1}\frac{1}{10(i+1)^2}\sum_{\substack{j\in I\\i_j=i}}q_j\\
 &\le\frac1{10}\sum_{j\in I}p_j+\sum_{i=0}^{k-1}\frac{3}{10(i+1)^2}\\
 &\le\frac3{10}+\sum_{i=0}^{\infty}\frac{3}{10(i+1)^2}\\
 &=\frac3{10}+\frac{\pi^2}{20}<1 .
\end{align*}
On the other hand, $a_j\ge1$ and the speed bound in \eqref{eq:rangeD} give
\[
 |I|N^{-19/20}\le\sum_{j\in I}\frac{a_j}{\nu_j}<1 .
\]
Thus $|I|<N^{19/20}$. Every day ends after finitely many jobs, and \eqref{eq:time} holds for the whole day.
\end{pf}

\begin{lemma}[Speeds and day boundaries in $\Schedule$]\label{lem:schedule-structure}
For the rule $\Schedule$ constructed in Section~\ref{sub:stage}, fix the random sequence $\omega$. For every input $a$ and every job $j$,
\[
 N^{9/10}\le\nu_j\le\nu_{j+1}\le N^{19/20},\qquad
 \chi_j=1\ \Longrightarrow\ a_j<N^{3/40}.
\]
Moreover, across all inputs, $\Schedule$ uses only $O(\log\log N)$ distinct speeds.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:schedule-structure}}
Fixing $\omega$ determines the thresholds $\kappa_0,\ldots,\kappa_{k-1}$ and hence the stage speeds $\nu(i)=10(i+1)^2D_i$. By Lemma~\ref{lem:stage} we have $0\le i_j\le k-1$. Thus, regardless of the input, the only possible values of $\nu_j$ are $\nu(0),\ldots,\nu(k-1)$, a set of size $k=O(\log\log N)$.

Since $D_{i+1}\ge 2D_i$, the speed $\nu(i)$ increases with $i$. The stage indices satisfy $i_j\le i_{j+1}$. Thus \eqref{eq:rangeD} gives
\[
 N^{9/10}\le 10D_0=\nu(0)\le\nu(i_j)\le\nu(i_{j+1})\le\nu(k-1)\le N^{19/20}.
\]
If $p_j=0$ in the day decision, the running total is unchanged and the stopping probability is $0$. Thus, if job $j$ ends a day, we must have $p_j=u_{\kappa_{i_j}}(a_j)/D_{i_j}>0$. By the definition of $u_{\kappa_{i_j}}(a_j)$ and the range of the thresholds,
\[
 a_j<\kappa_{i_j}\le N^{3/40}.
\]
\end{pf}

\subsection{Expected cost of each job}
\begin{pf}{Theorem~\ref{th:schedule}, expected cost}
Fix an input $a$ and a job $j$. By Lemma~\ref{lem:schedule-structure} the speeds are nondecreasing, so if job $j$ ends a day, the maximum speed that day is $\nu_j$. Thus
\[
 \cost(j)=\chi_j\nu_j^2 .
\]
Fix the thresholds $(\kappa_i)_i$ and the random draws for stage boundaries. The updates to $\mathrm{sum}_{\mathrm{stage}}$ do not use the day boundaries. Thus for each job $\ell$ we have fixed its stage $i_\ell$, speed $\nu_\ell$, and increment $p_\ell$.

For $t\le j$, let $E_t^{(1)}$ be the event that a day starts at job $t$. If that day ends at job $j$, then just before we add $p_j$, the running total $\mathrm{sum}_{\mathrm{day}}$ must satisfy
\begin{equation}\label{eq:twostarts}
 \sum_{\ell=t}^{j-1}p_\ell<2.
\end{equation}
In any realization, at most two actual starting indices $t\le j$ can satisfy \eqref{eq:twostarts}. Indeed, if there were three such indices $t_1<t_2<t_3\le j$, at least two days would end between $t_1$ and $t_3-1$, inclusive. Hence
\[
 \sum_{\ell=t_1}^{j-1}p_\ell
 \ge\sum_{\ell=t_1}^{t_2-1}p_\ell+\sum_{\ell=t_2}^{t_3-1}p_\ell>1+1=2,
\]
contradicting \eqref{eq:twostarts} for $t_1$.

For the day beginning at job $t$, we apply Lemma~\ref{lem:stop}. Step $\ell$ corresponds to job $t+\ell-1$, so the increments are $z_\ell=p_{t+\ell-1}$. The stopping time $T$ counts the jobs in this day, whose last job is $t+T-1$.

The event $E_t^{(1)}$ depends only on draws through job $t-1$. The decisions from job $t$ onward use fresh randomness, so the first bound in Lemma~\ref{lem:stop} gives
\[
 \Pr[\text{the day starting at job }t\text{ ends at job }j]
 =\Pr[E_t^{(1)}]\Pr[T=j-t+1]
 \le 2p_j\Pr[E_t^{(1)}] .
\]
Here we used $z_{j-t+1}=p_j$. Summing over the starting indices $t$ gives
\begin{align*}
 \Pr[\chi_j=1]
 &=\sum_{\substack{t\le j\\\sum_{\ell=t}^{j-1}p_\ell<2}}
    \Pr[\text{the day starting at job }t\text{ ends at job }j]\\
 &\le2p_j\sum_{\substack{t\le j\\\sum_{\ell=t}^{j-1}p_\ell<2}}\Pr[E_t^{(1)}]\\
 &=2p_j\,\E\!\left[\sum_{\substack{t\le j\\\sum_{\ell=t}^{j-1}p_\ell<2}}\ind{E_t^{(1)}}\right]
 \le4p_j .
\end{align*}
The probability and expectation are over the draws for day boundaries. The last inequality uses the fact that at most two starting indices satisfy \eqref{eq:twostarts}.

When $i_j=i$, the expected value of $\cost(j)=\chi_j\nu_j^2$ satisfies
\begin{align*}
 \E_{\text{day}}[\cost(j)]
 &=\nu(i)^2\Pr[\chi_j=1]\\
 &\le4\nu(i)^2p_j
 =400(i+1)^4D_i u_{\kappa_i}(a_j).
\end{align*}
Here again the expectation and probability are over the draws for day boundaries. Averaging also over the stage boundaries and thresholds gives
\begin{align*}
 \E_\omega[\cost(j)]
 &\le400\sum_{i=0}^{k-1}(i+1)^4\,\E[\ind{i_j=i}D_i u_{\kappa_i}(a_j)]\\
 &\le400\sum_{i=0}^{k-1}(i+1)^4\,\E[\ind{A_i}D_i u_{\kappa_i}(a_j)]\\
 &=400\sum_{i=0}^{k-1}(i+1)^4\,\Pr[A_i]\E_{\kappa_i}[D_i u_{\kappa_i}(a_j)]\\
 &\le400\sum_{i=0}^{k-1}(i+1)^4\,16^{-i}\E_{\kappa_i}[D_i u_{\kappa_i}(a_j)] .
\end{align*}
The second line uses $\{i_j=i\}\subseteq A_i$, the third uses independence of $A_i$ and $\kappa_i$, and the fourth uses Lemma~\ref{lem:stage}. The remaining expectation is over $\kappa_i$ drawn uniformly from $\mathcal H_i$.
\begin{align*}
 \E_{\kappa_i}[D_i u_{\kappa_i}(a_j)]
 &=\frac1{|\mathcal H_i|}\sum_{\kappa\in\mathcal H_i}
       \frac{1024N}{|\mathcal H_i|\kappa}u_\kappa(a_j)\\
 &\le\frac{1024N}{|\mathcal H_i|^2}\sum_{\kappa\in\mathcal H_i:\,\kappa>a_j}\frac{a_j}{\kappa}\\
 &\le\frac{1024N}{|\mathcal H_i|^2}\sum_{\ell\ge0}2^{-\ell}
 =\frac{2048N}{|\mathcal H_i|^2}.
\end{align*}
The first inequality uses the fact that for $\kappa\le a_j$ we have $u_\kappa(a_j)=0$, and otherwise $u_\kappa(a_j)\le a_j$. The second uses the fact that each candidate $\kappa$ is a power of $2$. Thus
\begin{align*}
 \E_\omega[\cost(j)]
 &\lesssim N\sum_{i=0}^{k-1}\frac{(i+1)^4\,16^{-i}}{|\mathcal H_i|^2}\\
 &=\frac{N}{|\mathcal H_0|^2}\sum_{i=0}^{k-1}(i+1)^4\,4^{-i}\\
 &\lesssim\frac{N}{(\ln N)^2}.
\end{align*}
The equality uses $|\mathcal H_i|=2^{-i}|\mathcal H_0|$. The last step follows from $|\mathcal H_0|\asymp\ln N$ and $\sum_{i\ge0}(i+1)^4\,4^{-i}<\infty$.
\end{pf}

\subsection{Stability of the entire output sequence}
\begin{pf}{Theorem~\ref{th:schedule}, stability}
Use the same random sequence $\omega$ on the inputs $a,b$. In particular, the threshold $\kappa_i$ in each stage is the same for both. For job $j$, write $U_j^{\mathrm{day}}$ for the uniform draw used to decide whether to end the day and $U_j^{\mathrm{stage}}$ for the one used to decide whether to end the stage. All these draws are independent and uniform on $[0,1)$, independently of the thresholds.

At job $j$ both runs use the same $U_j^{\mathrm{day}}$ for the day decision and the same $U_j^{\mathrm{stage}}$ for the stage decision. In each case a run stops if the draw is below its own stopping probability.

\paragraph{Probability of different stage boundaries.}
Fix the thresholds $(\kappa_i)_i$. Suppose that stage $i$ starts at the same job $s$ in both runs, and condition on the history up to that point. To apply Lemma~\ref{lem:stop} to stage $i$, use its threshold $\kappa_i$ and normalizing constant $D_i$ to define the two increment sequences starting at job $s$ by
\[
 z_\ell=\frac{v_{\kappa_i}(a_{s+\ell-1})}{D_i},\qquad
 z'_\ell=\frac{v_{\kappa_i}(b_{s+\ell-1})}{D_i}
 \qquad(\ell\ge1).
\]
At step $\ell$ the runs share $U_{s+\ell-1}^{\mathrm{stage}}$. The stopping times $T,T'$ count the jobs processed in stage $i$ on the respective inputs. Letting the cutoff tend to infinity in the second bound of Lemma~\ref{lem:stop} gives, conditional on this history,
\begin{align*}
 \Pr[T\ne T']
 &\le\frac8{D_i}\sum_{j\ge s}|v_{\kappa_i}(a_j)-v_{\kappa_i}(b_j)|\\
 &\le\frac{16}{D_i}\|a-b\|_1 .
\end{align*}
The second line uses the Lipschitz bound on $v_{\kappa_i}$. Averaging over the history and summing over the first stage at which the decisions differ gives
\[
 \Pr[\text{the speeds differ}]
 \le\sum_{i=0}^{k-1}\frac{16}{D_i}\|a-b\|_1
 \le\frac{16}{D_0}\|a-b\|_1\sum_{i\ge0}2^{-i}
 =\frac{32}{D_0}\|a-b\|_1 .
\]
The second inequality uses $D_i\ge2^iD_0$.

\paragraph{Probability of different day boundaries with identical speeds.}
Now fix the draws for stage boundaries and suppose the speed sequences agree. At job $j$, write $p_j,p'_j$ for the respective increments to the two day totals. Let $E_t$ be the event that the day boundaries have agreed so far and both runs start a new day at job $t$. Let $\mathcal D_t$ denote the event that $E_t$ occurs and this day ends at different jobs in the two runs.

Conditional on $E_t$, apply Lemma~\ref{lem:stop} to $z_\ell=p_{t+\ell-1}$ and $z'_\ell=p'_{t+\ell-1}$. The runs share the draw $U_{t+\ell-1}^{\mathrm{day}}$ at step $\ell$. Their days end at different jobs exactly when $T\ne T'$.

Since $\sum_j(a_j^2-1)\le N$ implies $a_j\to1$, for sufficiently large $j$ we have
\[
 a_j\le N^{1/15}/2\le \kappa_{i_j}/2,\qquad
 p_j=a_j/D_{i_j}\ge1/D_{k-1}.
\]
Thus the partial sum $\sum_{\ell=t}^j p_\ell$ starting at job $t$ reaches or exceeds $2$ after finitely many additions. Conditional on $E_t$, take the number of additions up to the first time this sum reaches or exceeds $2$ as the cutoff in Lemma~\ref{lem:stop}. The run on $a$ must stop by then. Hence if the stopping times differ, at least one run stops by the cutoff. The jobs $j$ through the cutoff are precisely those with $j\ge t$ and $\sum_{\ell=t}^{j-1}p_\ell<2$. Since $E_t$ depends only on the day decisions through job $t-1$, the second bound in Lemma~\ref{lem:stop} gives
\[
 \Pr[\mathcal D_t]
 \le8\Pr[E_t]\sum_{\substack{j\ge t\\\sum_{\ell=t}^{j-1}p_\ell<2}}|p_j-p'_j| .
\]
Summing over $t$ and interchanging the sums yields
\begin{align*}
 \sum_t\Pr[\mathcal D_t]
 &\le8\sum_j|p_j-p'_j|\sum_{\substack{t\le j\\\sum_{\ell=t}^{j-1}p_\ell<2}}\Pr[E_t]\\
 &\le16\sum_j|p_j-p'_j|\\
 &=16\sum_j\frac{|u_{\kappa_{i_j}}(a_j)-u_{\kappa_{i_j}}(b_j)|}{D_{i_j}}\\
 &\le\frac{16}{D_0}\sum_j|a_j-b_j| .
\end{align*}
In the second line we used $E_t\subseteq E_t^{(1)}$ and the bound of two on the number of starting indices satisfying \eqref{eq:twostarts}. The last inequality holds because $u_{\kappa_{i_j}}$ is $1$-Lipschitz and $D_{i_j}\ge D_0$.

When the speeds agree, the first day whose endpoints differ gives rise to some $\mathcal D_t$. Averaging over the draws for stage boundaries and using \eqref{eq:rangeD} yields
\begin{align*}
 &\Pr[\Schedule(a;\omega)\ne\Schedule(b;\omega)]\\
 &\quad=\Pr[\text{the speeds differ}]+\Pr[\text{the speeds agree but the day boundaries differ}]\\
 &\quad\le\frac{32}{D_0}\|a-b\|_1+\frac{16}{D_0}\|a-b\|_1\\
 &\quad\le\frac{48}{128N^{9/10}}\|a-b\|_1\le\frac{\|a-b\|_1}{N^{9/10}} .
\end{align*}
Averaging over the thresholds gives the stability bound \eqref{eq:stable} with $\Gamma=N^{9/10}$.
\end{pf}

\section{Construction and Analysis of the Random Partition Tree}\label{sec:tree}
\subsection{Choosing partition scales at each site}
We construct the tree $\mathcal T$ of Section~\ref{sec:frame} and prove \eqref{goal:tree}. At each $x\in S$, we treat scale $j$ as a job with workload $a_j(x)$ and group the jobs into days using $\Schedule$ from Section~\ref{sub:stage}. One child selection handles all scales in a day. We form the children at the last scale of that day.

Choose the root index $j_{\rm root}$ so that $\diam S\le 2^{-(j_{\rm root}+1)}<2\diam S$. The first scale we process is $j_{\rm root}+1$. For each $x\in S$, process the scales $j>j_{\rm root}$ in increasing order of index. Job $j-j_{\rm root}$ receives the workload $a_j(x)$ defined in Section~\ref{sec:growth}.
We check the input condition of Theorem~\ref{th:schedule}. With $N=\lceil6\sqrt L\rceil$, Lemma~\ref{lem:growth} gives
\[
 \sum_{j>j_{\rm root}}(a_j(x)^2-1)
 =\frac1{\sqrt L}\sum_{j>j_{\rm root}}g_j(x)\le\frac{6L}{\sqrt L}=6\sqrt L\le N .
\]
We use \textbf{the same random sequence $\omega$ at every site} and index the outputs by scale, writing
\[
 ((\chi_j(x),\nu_j(x)))_{j>j_{\rm root}}
 =\Schedule\bigl((a_j(x))_{j>j_{\rm root}};\omega\bigr)
 \qquad(x\in S).
\]
We include the day boundaries and speeds in $\mathcal T$.

Fix $x\in S$ and $j>j_{\rm root}$. Cut the sequence $j_{\rm root}+1,j_{\rm root}+2,\ldots$ immediately after each index $\ell$ for which $\chi_\ell(x)=1$. Each interval consists of the indices processed in one day. Let $I$ be the interval containing $j$. Substituting $N=\lceil6\sqrt L\rceil$ in Theorem~\ref{th:schedule} and Lemma~\ref{lem:schedule-structure} gives
\begin{align}
 &\sum_{\ell\in I}\frac{a_\ell(x)}{\nu_\ell(x)}\le1,\qquad
 L^{1/2}\E_\omega[\chi_j(x)\nu_j(x)^2]\lesssim\frac{L}{(\ln L)^2},\label{eq:day}\\
 &L^{0.70}\le L^{1/4}\nu_j(x)\le L^{0.73},\qquad
 |I|\le N^{19/20}\le L^{0.48},\label{eq:rates}\\
 &\chi_j(x)=1\ \Longrightarrow\ 
 \sqrt L+g_j(x)=\sqrt L\,a_j(x)^2< L^{0.58}.\label{eq:end}
\end{align}
The expectation in \eqref{eq:day} is over the common random sequence $\omega$ for fixed $x,j$. The first bound is \eqref{eq:time}. By Lemma~\ref{lem:schedule-structure} the speeds are nondecreasing, so the maximum speed in $I$ occurs at its right endpoint. Thus Theorem~\ref{th:schedule} gives
\[
 L^{1/2}\E_\omega[\chi_j(x)\nu_j(x)^2]
 \lesssim L^{1/2}\frac{N}{(\ln N)^2}
 \lesssim\frac{L}{(\ln L)^2}.
\]
The speed bounds in Lemma~\ref{lem:schedule-structure} and the time constraint \eqref{eq:time} give
\begin{align*}
 L^{1/4}\nu_j(x)&\ge L^{1/4}N^{9/10}\ge L^{0.70},\\
 L^{1/4}\nu_j(x)&\le L^{1/4}N^{19/20}\le 7^{19/20}L^{0.725}\le L^{0.73},\\
 |I|N^{-19/20}&\le \sum_{\ell\in I}\frac{a_\ell(x)}{\nu_\ell(x)}\le1,\\
 |I|&\le N^{19/20}\le7^{19/20}L^{0.475}\le L^{0.48}.
\end{align*}
Here we used $6\sqrt L\le N\le7\sqrt L$ and took $m$ sufficiently large. Finally, if $\chi_j(x)=1$, Lemma~\ref{lem:schedule-structure} gives $a_j(x)<N^{3/40}$, so
\[
 \sqrt L+g_j(x)=\sqrt L\,a_j(x)^2
 <\sqrt L\,N^{3/20}\le7^{3/20}L^{0.575}<L^{0.58}.
\]

\subsection{Forming the children of a node}
Start at the root $S$ and stop at each singleton. At any node $A$ containing at least two points, we maintain the invariant that the next day starts at scale $j_A+1$ for every point of $A$. At the root, $j_A=j_{\rm root}$, so this scale corresponds to the first job.

For each $x\in A$, find the next right endpoint
\[
 j=\min\{\ell>j_A:\chi_\ell(x)=1\}.
\]
Group points that have both the same endpoint $j$ and the same speed sequence $(\nu_\ell(x))_{j_A<\ell\le j}$. For each group $E$, form children as follows.
\begin{enumerate}
\item In $E$, use a fixed ordering to construct a maximal subset $Q_E$ with pairwise distances greater than $2^{-j}/8$.
\item Draw a radius $R$ uniformly from $[2^{-j}/4,2^{-j}/2]$ and an independent uniform permutation of all of $S$. The draws for the different groups and $\omega$ are mutually independent. For each $x\in S$, choose as its center the first point of $\ball(x,R)$ in the permutation. Grouping points with the same center gives a partition of $S$ called the CKR partition. For $x\in E$, let $f_E(x)$ be the point of $Q_E$ closest to this center, breaking ties in a fixed order.
\item For each $x_B\in f_E(E)\subseteq Q_E$, use this point as a representative and define its child $B$ and index $j_B$ by
\[
 B=\{x\in E:f_E(x)=x_B\},\qquad j_B=j.
\]
For every $x\in B$ the next day starts at $j_B+1$, so we recurse on $B$.
\end{enumerate}
Fix $x\in B$ and let $z$ be the center chosen by $x$ in Step~2. By maximality in Step~1, there is a point $y\in Q_E$ with $d(x,y)\le2^{-j}/8$. Since $x_B=f_E(x)$ is the point closest to $z$ in $Q_E$,
\begin{align*}
 d(x,x_B)&\le d(x,z)+d(z,x_B)\\
 &\le d(x,z)+d(z,y)\\
 &\le 2d(x,z)+d(x,y)\\
 &\le2R+2^{-j}/8\le(1+1/8)2^{-j}.
\end{align*}
For any $x,x'\in B$ we have $d(x,x')\le d(x,x_B)+d(x_B,x')$. Since $j_B=j$, this gives
\begin{equation}\label{eq:radius}
 d(x,x_B)\le2\cdot2^{-j_B}\quad(x\in B),\qquad \diam B\le4\cdot2^{-j_B}.
\end{equation}
Thus the representative $x_B$ meets the assumption of Section~\ref{sub:treedata}. Since $x_B\in Q_E\subseteq E$, for each $x\in B$ we have
\[
 (\chi_\ell(x),\nu_\ell(x))=(\chi_\ell(x_B),\nu_\ell(x_B))
 \qquad(j_A<\ell\le j_B).
\]
We refer to this range of indices as the interval of child $B$. Each step down the tree increases the index by at least one, since $j_B\ge j_A+1$. After finitely many steps $4\cdot2^{-j_B}<\min_{x,y\in S:\,x\ne y}d(x,y)$, so by \eqref{eq:radius} every branch ends at a singleton leaf.

Distinct children from the same group $E$ have distinct representatives in $Q_E$, so their representatives are more than $2^{-j}/8$ apart. To count representatives by group in Section~\ref{sec:price}, we bound the number of groups. For an interval of length $q$, \eqref{eq:rates} gives $q\le L^{0.48}$ and the right endpoint is $j_A+q$. By Lemma~\ref{lem:schedule-structure}, once we fix the common random sequence $\omega$, there are only $O(\log\log N)$ distinct speeds across all sites. Since $N=\lceil6\sqrt L\rceil$, for sufficiently large $L$ there are at most $L$ speeds and thus at most $L^q$ speed sequences of length $q$. Hence
\begin{equation}\label{eq:numE}
 \#\{\text{groups $E$ formed at node $A$}\}
 \le\sum_{q=1}^{\lfloor L^{0.48}\rfloor}L^q
 \le L^{0.48}L^{L^{0.48}}
 =\exp(o(\sqrt L)).
\end{equation}
The last equality follows from $(0.48+L^{0.48})\ln L=o(\sqrt L)$.

\subsection{The comparison metric}\label{sub:metric}
We now specify the comparison metric $\delta_A$ from Section~\ref{sec:frame}. For each $B\in\ch(A)$, compute the speeds of its representative $x_B$ up to the common endpoint $\max_{D\in\ch(A)}j_D$. At scale $j$, if $\nu_j(x_B)=\nu_j(x_C)$, we scale $\rho(B,C)$ by a factor proportional to the square of this common speed and cap the result at $L^{1.40}2^{-j}$. If the speeds differ, we use the cap itself. Thus, for $j_A<j\le\max_{D\in\ch(A)}j_D$, set
\[
 \delta_{A,j}(B,C)=
 \begin{cases}
 \min\{L^{1/2}\nu_j(x_B)^2\rho(B,C),\,L^{1.40}2^{-j}\}
   &\nu_j(x_B)=\nu_j(x_C),\\
 L^{1.40}2^{-j}&\text{otherwise}
 \end{cases}.
\]
For a sufficiently large absolute constant $c$, define
\begin{equation}\label{eq:metric}
 \delta_A(B,C)=c\max\left\{L^{1.40}\rho(B,C),\
 \max_{j_A<j\le\max_{D\in\ch(A)}j_D}\delta_{A,j}(B,C)\right\}.
\end{equation}
We assume $c\ge1$ and choose its value at the end of Section~\ref{sec:price}. The factor $L^{1.40}$ is the square of the lower bound $L^{0.70}$ on $L^{1/4}\nu_j$ in \eqref{eq:rates}. When the speeds agree, the multiplier $L^{1/2}\nu_j(x_B)^2$ is always at least this large.

\begin{lemma}\label{lem:metric}
The function $\delta_A$ is a metric with $\diam(\delta_A)\le10cL^{1.40}2^{-(j_A+1)}$. Also, $\diam(\rho)\le10\cdot2^{-(j_A+1)}$. To compute the comparison distance for a pair of children, it suffices to consider $j\le\min(j_B,j_C)$.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:metric}}
Fix a scale $j$ and three children $B,C,D$. If all three speeds agree, we multiply the three distances under $\rho$ by a common factor and truncate at $L^{1.40}2^{-j}$. This preserves the triangle inequality since for nonnegative $u,v,w$,
\[
 \min\{u+v,w\}\le\min\{u,w\}+\min\{v,w\}.
\]
If there are at least two distinct speeds, at least two distances attain the cap $L^{1.40}2^{-j}$, so the triangle inequality still holds. Since the range of $j$ is common to all pairs,
\begin{align*}
 c\max_j\delta_{A,j}(B,C)
 &\le c\max_j\bigl(\delta_{A,j}(B,D)+\delta_{A,j}(D,C)\bigr)\\
 &\le c\max_j\delta_{A,j}(B,D)+c\max_j\delta_{A,j}(D,C)\\
 &\le\delta_A(B,D)+\delta_A(D,C).
\end{align*}
Also, $cL^{1.40}\rho(B,C)\le cL^{1.40}(\rho(B,D)+\rho(D,C))\le\delta_A(B,D)+\delta_A(D,C)$. Taking the maximum of these bounds gives the triangle inequality for $\delta_A(B,C)$. The definition of the comparison metric $\delta_A$ in \eqref{eq:metric} gives symmetry and $\delta_A(B,B)=0$. For $B\ne C$ it gives $\delta_A(B,C)\ge cL^{1.40}\rho(B,C)>0$.

We have $\diam A\le4\cdot2^{-j_A}$ away from the root and $\diam S\le2^{-(j_A+1)}$ at the root. Since $x_B,x_C\in A$,
\[
 \rho(B,C)\le\diam A+2^{-j_B}+2^{-j_C}\le4\cdot 2^{-j_A}+2\cdot2^{-(j_A+1)}=10\cdot2^{-(j_A+1)} .
\]
It follows that
\begin{align*}
 \delta_A(B,C)
 &\le c\max\{L^{1.40}\diam(\rho),\,L^{1.40}2^{-(j_A+1)}\}\\
 &\le 10cL^{1.40}2^{-(j_A+1)} .
\end{align*}
Finally, if $B\ne C$ and $j>\min(j_B,j_C)$, then
\[
 \delta_{A,j}(B,C)\le L^{1.40}2^{-j}
 \le L^{1.40}\max\{2^{-j_B},2^{-j_C}\}\le L^{1.40}\rho(B,C).
\]
Thus when computing $\delta_A$ from \eqref{eq:metric} we can omit all terms in this range.
\end{pf}

\subsection{The first scale at which two schedules differ}
Fix distinct $x,y\in S$. We call the pair $(\chi_j(x),\nu_j(x))$ consisting of the day boundary indicator and the speed at scale $j$ the \emph{record} of $x$ at that scale. Define the first index at which the two records differ by
\[
 j_\times=\min\{j>j_{\rm root}:(\chi_j(x),\nu_j(x))\ne(\chi_j(y),\nu_j(y))\},
\]
with $\min\varnothing=\infty$ and $2^{-\infty}=0$.

For each $j$, replace all workloads at indices $\ell>j$ in both sequences by $1$. The resulting sequences still satisfy $\sum_\ell(a_\ell^2-1)\le N$. Since the rule is online, their records through index $j$ are unchanged. The probability of $j_\times\le j$ is thus at most the probability that the two modified output sequences differ. By Theorem~\ref{th:schedule}, $\Schedule$ is $N^{9/10}$-stable, so \eqref{eq:stable} yields
\[
 \Pr[j_\times\le j]\le N^{-9/10}\sum_{j_{\rm root}<\ell\le j}|a_\ell(x)-a_\ell(y)|.
\]
Expanding the expectation according to the first index of disagreement gives
\begin{equation}\label{eq:first}
\begin{aligned}
 \E_\omega[2^{-j_\times}]
 &=\sum_{j>j_{\rm root}}2^{-j}\Pr[j_\times=j]\\
 &\le\sum_{j>j_{\rm root}}2^{-j}\Pr[j_\times\le j]\\
 &\le N^{-9/10}\sum_{j>j_{\rm root}}2^{-j}
               \sum_{j_{\rm root}<\ell\le j}|a_\ell(x)-a_\ell(y)|\\
 &=N^{-9/10}\sum_{\ell>j_{\rm root}}|a_\ell(x)-a_\ell(y)|\sum_{j\ge\ell}2^{-j}\\
 &=2N^{-9/10}\sum_{\ell>j_{\rm root}}2^{-\ell}|a_\ell(x)-a_\ell(y)|\\
 &\lesssim N^{-9/10}\sqrt L\,d(x,y)\lesssim L^{0.05}d(x,y).
\end{aligned}
\end{equation}
The expectation is over the random sequence $\omega$ of $\Schedule$ for fixed $x,y$. The last line uses \eqref{eq:growth} and then $N\ge6\sqrt L$.

\subsection{Bounding the cost of a single optimal edge}
\begin{proposition}\label{prop:tree}
The partition tree $\mathcal T$ constructed above satisfies \eqref{goal:tree}.
\end{proposition}
\begin{pf}{Proposition~\ref{prop:tree}}
The case $x=y$ is immediate, so suppose $x\ne y$. Let $A$ be the first node separating the points into distinct children $B\ni x,C\ni y$, and let $J=\min(j_B,j_C)$ be the earlier of their two right endpoints. Starting at $B$, the internal nodes $V$ containing $x$ have strictly increasing indices $j_V$ starting at $j_B$. Lemma~\ref{lem:metric} therefore gives
\begin{align*}
 \Pi(x,y)-\delta_A(B,C)
 &=\sum_{\substack{V\text{ is a proper descendant of }A\\V\text{ is internal},\ x\in V}}
      \diam(\delta_V)\\
 &\le10cL^{1.40}\sum_{j\ge j_B}2^{-(j+1)}
 =10cL^{1.40}2^{-j_B}\\
 &\le10cL^{1.40}\rho(B,C)\le10\delta_A(B,C).
\end{align*}
The last line uses the definition of $\rho$ and the formula for $\delta_A$ in \eqref{eq:metric}. Also, \eqref{eq:radius} gives
\begin{align*}
 \rho(B,C)
 &=d(x_B,x_C)+2^{-j_B}+2^{-j_C}\\
 &\le d(x_B,x)+d(x,y)+d(y,x_C)+2^{-j_B}+2^{-j_C}\\
 &\le d(x,y)+3(2^{-j_B}+2^{-j_C})\\
 &\le d(x,y)+6\cdot2^{-J}.
\end{align*}

\paragraph{The records differ by the earlier endpoint.}
Suppose $j_\times\le J$. The points stayed together all the way down to $A$, so $j_A<j_\times$. For $j_A<j<j_\times$ we have
\[
 \nu_j(x_B)=\nu_j(x)=\nu_j(y)=\nu_j(x_C)
\]
and hence by \eqref{eq:rates},
\[
 \delta_{A,j}(B,C)\le (L^{1/4}\nu_j(x))^2\rho(B,C)
 \le L^{1.46}\rho(B,C).
\]
For $j\ge j_\times$ we have $\delta_{A,j}(B,C)\le L^{1.40}2^{-j}\le L^{1.40}2^{-j_\times}$. Substitution into the definition of $\delta_A$ in \eqref{eq:metric} yields
\begin{align*}
 \Pi(x,y)
 &\le11\delta_A(B,C)\\
 &\le11c\max\{L^{1.46}\rho(B,C),L^{1.40}2^{-j_\times}\}\\
 &\le11cL^{1.46}\bigl(d(x,y)+6\cdot2^{-J}+2^{-j_\times}\bigr)\\
 &\lesssim L^{1.46}(d(x,y)+2^{-j_\times}).
\end{align*}
The last line uses $j_\times\le J$.

\paragraph{The points separate while their records still agree.}
Suppose $J<j_\times$. Since $J$ is a right endpoint for at least one point and the records agree, $\chi_J(x)=\chi_J(y)=1$. Thus $j_B=j_C=J$. By Lemma~\ref{lem:metric}, computing $\delta_A(B,C)$ only requires scales through $J$. The common speed is nondecreasing on the interval, and $L^{1/2}\nu_J(x)^2\ge L^{1.40}$. Hence
\begin{equation}\label{eq:equalrate}
 \begin{aligned}
 \Pi(x,y)&\le11\delta_A(B,C)\\
 &\le11c\max\Bigl\{L^{1.40},\,\max_{j_A<j\le J}L^{1/2}\nu_j(x)^2\Bigr\}\rho(B,C)\\
 &=11cL^{1/2}\nu_J(x)^2\rho(B,C)\\
 &\lesssim L^{1/2}\nu_J(x)^2(d(x,y)+2^{-J}).
 \end{aligned}
\end{equation}
If $2^{-J}\le8d(x,y)$, then
\[
 \Pi(x,y)\lesssim (L^{1/4}\nu_J(x))^2\cdot9d(x,y)
 \lesssim L^{1.46}d(x,y).
\]
The last step uses \eqref{eq:rates}. In the remaining case we bound the probability that $J$ equals each possible index $j$.

Fix the common sequence $\omega$, which determines all boundaries and speeds. Consider an index $j$ with $2^{-j}>8d(x,y)$. For $J=j<j_\times$ to occur, the two points must be in the same group $E$ with endpoint $j$ and satisfy $f_E(x)\ne f_E(y)$. Condition on the history just before drawing the radius $R$ and permutation for this group $E$. If $\ball(x,d(x,y))$ lies in a single part of the CKR partition of $S$, both points choose the same center, giving $f_E(x)=f_E(y)$. Applying the CKR partition bound of Mendel and Naor~\cite[Lemma 3.1]{mn} to $S$ at scale $2^{-j}$ with ball radius $d(x,y)$ gives
\begin{align*}
 \Pr[f_E(x)\ne f_E(y)\mid\text{history}]
 &\le1-\left(\frac{|\ball(x,2^{-j}/8)|}{|\ball(x,2^{-j})|}\right)^{16\cdot2^jd(x,y)}\\
 &\le16\cdot2^jd(x,y)\ln\frac{|\ball(x,2^{-j})|}{|\ball(x,2^{-j}/8)|}\\
 &\le16\cdot2^jd(x,y)\ln\frac{|\ball(x,8\cdot2^{-j})|}{|\ball(x,2^{-j}/8)|}\\
 &\lesssim 2^jd(x,y)g_j(x).
\end{align*}
The second line uses $1-e^{-v}\le v$, and the third enlarges the ball in the numerator. The last step uses \eqref{eq:ratio} with $\tau=1/2$. We sample a permutation of all of $S$ because the balls are measured in $S$.

The right endpoints strictly increase down the tree, so the points have at most one opportunity to be in the same group with endpoint $j$, and then $\chi_j(x)=1$. Averaging over the history gives
\[
 \Pr[J=j<j_\times\mid\omega]
 \lesssim\chi_j(x)2^jd(x,y)g_j(x).
\]
When $2^{-j}>8d(x,y)$, we obtain from \eqref{eq:equalrate} that
\begin{align*}
 &\E[\Pi(x,y)\ind{J=j<j_\times}\mid\omega]\\
 &\quad\lesssim L^{1/2}\nu_j(x)^2(d(x,y)+2^{-j})\Pr[J=j<j_\times\mid\omega]\\
 &\quad\lesssim L^{1/2}\nu_j(x)^2\,2^{-j}\cdot\chi_j(x)2^jd(x,y)g_j(x)\\
 &\quad=L^{1/2}\chi_j(x)\nu_j(x)^2d(x,y)g_j(x).
\end{align*}
Here the expectation is over the radii and permutations of the groups. The third line uses $d(x,y)+2^{-j}\le2\cdot2^{-j}$ and the preceding separation probability bound.

\paragraph{Combining the three cases.}
Combining the case $j_\times\le J$ with the case in which $J<j_\times$ and $2^{-J}\le8d(x,y)$ gives
\begin{align*}
 &\E_{\mathcal T}\bigl[\Pi(x,y)\ind{j_\times\le J\ \text{or}\ 2^{-J}\le8d(x,y)}\bigr]\\
 &\quad\lesssim L^{1.46}(d(x,y)+\E_\omega[2^{-j_\times}])\\
 &\quad\lesssim L^{1.46}(1+L^{0.05})d(x,y)\lesssim L^{1.51}d(x,y).
\end{align*}
The last line uses \eqref{eq:first}. For the remaining case, we average the conditional expectation above over $\omega$ to obtain
\begin{align*}
 &\E_{\mathcal T}\bigl[\Pi(x,y)\ind{J<j_\times,\ 2^{-J}>8d(x,y)}\bigr]\\
 &\quad=\sum_{\substack{j>j_{\rm root}\\2^{-j}>8d(x,y)}}
 \E_\omega\bigl[\E[\Pi(x,y)\ind{J=j<j_\times}\mid\omega]\bigr]\\
 &\quad\lesssim d(x,y)\sum_{j>j_{\rm root}}g_j(x)L^{1/2}\E_\omega[\chi_j(x)\nu_j(x)^2]\\
 &\quad\lesssim d(x,y)\frac{L}{(\ln L)^2}\sum_{j>j_{\rm root}}g_j(x)\\
 &\quad\le d(x,y)\frac{6L^2}{(\ln L)^2}.
\end{align*}
In the third line we extend the sum by adding nonnegative terms. The fourth and fifth lines use \eqref{eq:day} and \eqref{eq:growth}, respectively. Thus
\[
 \E_{\mathcal T}[\Pi(x,y)]\lesssim\left(L^{1.51}+\frac{L^2}{(\ln L)^2}\right)d(x,y)
 \lesssim\frac{L^2}{(\ln L)^2}d(x,y).
\]
\end{pf}

\section{Site Selection}\label{sec:pos}
\subsection{Ordinary and special requests}
We construct the procedure $\SelectLocation(C,\cdot)$ from Section~\ref{sub:procedures} and prove Requirement~\ref{req:pos} and the bound \eqref{goal:pos}. In a finite metric space $(C,d)$, each site $y\in C$ has capacity $b_y$. We assume that the input sequence $(u_\ell)_{\ell=1}^{\ell_{\max}}$ satisfies
\[
 u_\ell\in C\cup\{\bot\},\qquad
 \ell_{\max}\le b(C),\qquad
 \sum_{\ell=1}^{\ell_{\max}}\ind{u_\ell=y}\le b_y\quad(y\in C)
\]
For an ordinary request $u_\ell\in C$, returning site $s_\ell^{\rm pos}$ costs $d(u_\ell,s_\ell^{\rm pos})$. A special request $u_\ell=\bot$ corresponds to serving a request from outside child $C$ at a site in $C$. We account for the distance between children in \eqref{goal:child}, so we charge zero for site selection in this case. Denote the total number of special requests by $e=\sum_\ell\ind{u_\ell=\bot}$.

Let $m$ be an upper bound on $|C|$ and let $2^{-j_C}$ be a scale satisfying $\diam C\le4\cdot2^{-j_C}$. In the tree, $C$ is the child selected by its parent. Both conditions then follow from $m=|S|$ and \eqref{eq:radius}.

\begin{proposition}\label{prop:pos}
Fix $0<\tau\le1$ and partition $C$ into nonempty parts $G_z$ of diameter at most $2\tau 2^{-j_C}$, indexed by $Q$. There exists an online procedure satisfying Requirement~\ref{req:pos} such that for every admissible input sequence,
\[
 \E\biggl[\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})\biggr]
 \le 6e\cdot2^{-j_C}(\ln|Q|+\tau\ln m).
\]
The expectation is over the randomness of site selection for a fixed partition and input sequence. For the children constructed in Section~\ref{sec:tree}, we can make this bound $O(eL^{0.82}2^{-j_C})$, as required by \eqref{goal:pos}.
\end{proposition}

If $e=0$, the number of ordinary requests at each $y$ is at most $b_y$, so we can always return $s_\ell^{\rm pos}=u_\ell$. However, suppose $b_y=1$ and we return $y$ on a special request $u_\ell=\bot$. A later ordinary request $u_{\ell'}=y$ must then receive $s_{\ell'}^{\rm pos}\ne y$.

We maintain a record of where requests are placed, separate from the sites actually returned. In the record we always place an ordinary request $u_{\ell'}=y$ at $y$, moving special requests if necessary. In the preceding example, moving the special request from $y$ to an available site $z$ increases the recorded load at $z$ by one. Returning this $z$ as $s_{\ell'}^{\rm pos}$ incurs cost $d(y,z)$, exactly the distance moved by the special request. Even if several special requests move, we return the site whose load increases by one and bound the cost by the sum of the distances moved.

\subsection{Sampling a site and deleting one site}
Fix $\tau$ and the partition $(G_z)_{z\in Q}$ of Proposition~\ref{prop:pos}. For now, suppose we are given the set of sites available to one special request. In the next subsection we derive it from the recorded placements of other requests.

Given a nonempty set $F$ of available sites, assign each $G_z$ weight $|G_z\cap F|^\tau$. Define the total weight $W(F)$ and the probability $\mu_F(y)$ of selecting site $y$ by
\[
 W(F)=\sum_{z\in Q}|G_z\cap F|^\tau,\qquad
 \mu_F(y)=\frac{|G_z\cap F|^{\tau-1}}{W(F)}\quad(y\in G_z\cap F),
\]
with $\mu_F(y)=0$ for $y\notin F$. Equivalently, with probability $|G_z\cap F|^\tau/W(F)$ choose $G_z$ and then sample a site uniformly from $G_z\cap F$. A smaller $\tau$ reduces the bias toward parts with many available sites. It can also increase the number of moves within a part, which is why we require $\diam G_z$ to be at most $2\tau 2^{-j_C}$.

Suppose a deletion leaves $F'=F\setminus\{v\}\ne\varnothing$. Keep the site previously drawn from $\mu_F$ if it belongs to $F'$. Only if it was $v$ do we resample, choosing each $y\in F'$ with probability
\begin{equation}\label{eq:resample}
 \frac{\mu_{F'}(y)-\mu_F(y)}{\mu_F(v)}.
\end{equation}
For $y\in G_z\cap F'$,
\[
 \mu_{F'}(y)=\frac{|G_z\cap F'|^{\tau-1}}{W(F')}
 \ge\frac{|G_z\cap F|^{\tau-1}}{W(F')}
 \ge\frac{|G_z\cap F|^{\tau-1}}{W(F)}=\mu_F(y).
\]
The first inequality uses $\tau-1\le0$ and the second uses $W(F')\le W(F)$. Summing the numerator over $y\in F'$ gives $1-(1-\mu_F(v))=\mu_F(v)$. Thus \eqref{eq:resample} defines a probability distribution, and after the update the probability that the selected site is $y$ is
\[
 \mu_F(y)+\mu_F(v)\frac{\mu_{F'}(y)-\mu_F(y)}{\mu_F(v)}=\mu_{F'}(y).
\]
If $F'=F$, keep the original site.

\subsection{Updating the record and choosing the actual output}
Immediately before request $\ell$, let $a_y=\sum_{i<\ell}\ind{u_i=y}$ count ordinary requests at site $y$ and $e'=\sum_{i<\ell}\ind{u_i=\bot}$ count special requests. Write $v_h$ for the recorded site of the $h$-th special request in arrival order. Define the residual capacity $c_h(y)$ and the set $F_h$ of available sites by
\[
 c_h(y)=b_y-a_y-\sum_{i<h}\ind{v_i=y},\qquad F_h=\{y\in C:c_h(y)>0\}
 \qquad(1\le h\le e'+1).
\]
Thus $c_h(y)$ is the capacity left at $y$ after placing the $a_y$ ordinary requests there and those among the first $h-1$ special requests with $v_i=y$ at $y$. In particular, $c_{e'+1}$ is the vector of remaining capacities after recording all requests so far.

For a special request $u_\ell=\bot$, draw $v_{e'+1}\sim\mu_{F_{e'+1}}$ and return $s_\ell^{\rm pos}=v_{e'+1}$.

For an ordinary request $u_\ell\in C$, increase $a_{u_\ell}$ by one and update the record in the following order. Primes denote updated quantities.
\begin{enumerate}
\item Set $c'_1=c_1-\mathbf e_{u_\ell}$, where $\mathbf e_{u_\ell}$ is the unit vector for site $u_\ell$.
\item For $h=1,\ldots,e'$ in order, compute $F'_h=\{z\in C:c'_h(z)>0\}$. Using the rule of the previous subsection, including \eqref{eq:resample}, for the change from $F_h$ to $F'_h$, update $v_h$ to $v'_h$ and set $c'_{h+1}=c'_h-\mathbf e_{v'_h}$.
\item Return the site $s_\ell^{\rm pos}$ satisfying $c'_{e'+1}=c_{e'+1}-\mathbf e_{s_\ell^{\rm pos}}$.
\end{enumerate}
Use independent randomness for all initial draws and resampling steps across all $h$.

\begin{lemma}\label{lem:cascade}
On every admissible input sequence the procedure is well defined and satisfies Requirement~\ref{req:pos}. For each ordinary request $u_\ell\in C$,
\[
 d(u_\ell,s_\ell^{\rm pos})\le\sum_{h=1}^{e'}d(v_h,v'_h).
\]
\end{lemma}
\begin{pf}{Lemma~\ref{lem:cascade}}
After adding an ordinary request $u_\ell\in C$, admissibility still gives, for each $z\in C$, the bound $a_z\le b_z$. Thus $c'_1$ is nonnegative. Using the updated counts $a_z$, for $h\le e'$ we have
\[
 \sum_{z\in C}c'_h(z)=b(C)-\sum_{z\in C}a_z-(h-1)\ge e'-h+1>0 .
\]
The inequality holds because the updated total satisfies $\sum_z a_z+e'\le b(C)$. Hence if $c'_h$ is nonnegative, then $F'_h$ is nonempty, and using one server from it leaves $c'_{h+1}$ nonnegative. When a special request arrives, the same bound on the total guarantees at least one available server.

Next, for $u_\ell\in C$ we show that for every $h$ there is a site $z_h$ such that $c'_h=c_h-\mathbf e_{z_h}$. Initially $z_1=u_\ell$. Suppose $c'_h=c_h-\mathbf e_{z_h}$. If $c_h(z_h)\ge2$, then $F'_h=F_h$, and if $c_h(z_h)=1$, then $F'_h=F_h\setminus\{z_h\}$. Thus the update rule of the previous subsection applies. If $v'_h=v_h$, we subtract the same vector $\mathbf e_{v_h}$ from both $c'_h,c_h$, so $z_{h+1}=z_h$. If $v'_h\ne v_h$, then $v_h=z_h$, giving
\[
 c'_{h+1}=c_h-\mathbf e_{v_h}-\mathbf e_{v'_h}=c_{h+1}-\mathbf e_{v'_h},
\]
Thus $z_{h+1}=v'_h$. The output $s_\ell^{\rm pos}=z_{e'+1}$ in Step~3 is therefore unique. For every input, including $u_\ell=\bot$, the vector of remaining capacities after recording all requests decreases by $\mathbf e_{s_\ell^{\rm pos}}$. It starts at $(b_y)_{y\in C}$ and stays nonnegative, so each $y$ is returned at most $b_y$ times. This proves Requirement~\ref{req:pos}.

Finally, for $u_\ell\in C$, both $v'_h=v_h$ and $v'_h\ne v_h$ give $d(z_h,z_{h+1})=d(v_h,v'_h)$. Thus
\[
 d(u_\ell,s_\ell^{\rm pos})=d(z_1,z_{e'+1})
 \le\sum_{h=1}^{e'}d(z_h,z_{h+1})
 =\sum_{h=1}^{e'}d(v_h,v'_h).
\]
\end{pf}

\subsection{Distance traveled by one recorded request}
Consider the $h$-th special request. Let $n_h$ count the subsequent ordinary requests. After processing $t$ of them, denote the values of $F_h,v_h$ by $F_h^{(t)},v_h^{(t)}$, respectively. Here $t=0$ refers to the instant just after placing this special request. We bound its total distance traveled,
\[
 D_h=\sum_{t=1}^{n_h}d(v_h^{(t-1)},v_h^{(t)}).
\]
Fix the randomness used for the first $h-1$ special requests. Each $c_h(y)$ is determined by the counts $a_y$ of ordinary requests and the sites $v_1,\ldots,v_{h-1}$, so this fixes $F_h^{(0)},\ldots,F_h^{(n_h)}$. The draws for the $h$-th special request retain their original distribution under this conditioning. By induction, the initial draw and \eqref{eq:resample} give $v_h^{(t)}\sim\mu_{F_h^{(t)}}$.

Consider one update from $F$ to $F'$. When the recorded site initially has law $\mu_F$, we bound the expected distance moved by the decrease in $\ln W$. Both are zero if $F'=F$. If $F'=F\setminus\{v\}$ with $v\in G_z$, then
\begin{align*}
 \ln W(F)-\ln W(F')&\ge1-\frac{W(F')}{W(F)}\\
 &=\frac{|G_z\cap F|^\tau-(|G_z\cap F|-1)^\tau}{W(F)}\\
 &\ge\frac{\tau |G_z\cap F|^{\tau-1}}{W(F)} .
\end{align*}
The first inequality uses $-\ln u\ge1-u$ and the last uses a tangent to the concave function $u^\tau$. A move within $G_z$ can occur only when the original site is $v$. Its contribution to the expected distance is therefore at most
\[
 \diam G_z\cdot\mu_F(v)\le 2\tau 2^{-j_C}\frac{|G_z\cap F|^{\tau-1}}{W(F)}
 \le 2\cdot2^{-j_C}\bigl(\ln W(F)-\ln W(F')\bigr).
\]

A request recorded outside $G_z$ stays where it is. Thus the probability of moving out of $G_z$ is
\begin{align*}
 &\sum_{y\in C\setminus G_z}(\mu_{F'}(y)-\mu_F(y))\\
 &\quad=\bigl(W(F)-|G_z\cap F|^\tau\bigr)\left(\frac1{W(F')}-\frac1{W(F)}\right)\\
 &\quad\le W(F')\left(\frac1{W(F')}-\frac1{W(F)}\right)\\
 &\quad=1-\frac{W(F')}{W(F)}
 \le\ln W(F)-\ln W(F').
\end{align*}
The first inequality holds because the total weight of the parts other than $G_z$ is unchanged and is at most $W(F')$. A move out of the part has length at most $\diam C\le4\cdot2^{-j_C}$. Adding the two contributions for the update $F_h^{(t-1)}\to F_h^{(t)}$ gives
\[
 \E\bigl[d(v_h^{(t-1)},v_h^{(t)})\bigr]
 \le (2+4)2^{-j_C}\bigl(\ln W(F_h^{(t-1)})-\ln W(F_h^{(t)})\bigr).
\]
Summing over the updates yields
\begin{align*}
 \E[D_h]
 &\le6\cdot2^{-j_C}\sum_{t=1}^{n_h}
 \bigl(\ln W(F_h^{(t-1)})-\ln W(F_h^{(t)})\bigr)\\
 &=6\cdot2^{-j_C}\bigl(\ln W(F_h^{(0)})-\ln W(F_h^{(n_h)})\bigr)\\
 &\le6\cdot2^{-j_C}\ln W(F_h^{(0)})\\
 &\le6\cdot2^{-j_C}(\ln|Q|+\tau\ln m).
\end{align*}
The expectation is over draws for the $h$-th special request with those for the preceding $h-1$ special requests fixed. The third line uses $W(F_h^{(n_h)})\ge1$ and the fourth uses $W(F_h^{(0)})=\sum_z|G_z\cap F_h^{(0)}|^\tau\le |Q|m^\tau$. The bound persists after averaging over the fixed draws.

\begin{pf}{Proposition~\ref{prop:pos}}
Regrouping the right-hand sides of the bound in Lemma~\ref{lem:cascade} by the special request that moves gives
\begin{align*}
 \sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})
 &\le \sum_{h=1}^e\sum_{t=1}^{n_h}d(v_h^{(t-1)},v_h^{(t)})=\sum_{h=1}^e D_h .
\end{align*}
Indeed, the movement of the $h$-th record is counted once for each of the $n_h$ subsequent ordinary requests. Thus
\[
 \E\biggl[\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})\biggr]
 \le\sum_{h=1}^e\E[D_h]\le6e\cdot2^{-j_C}(\ln|Q|+\tau\ln m).
\]
The expectation is over the randomness of site selection for a fixed input sequence.

It remains to bound $\ln |Q|$ in the tree. For a child $C$, choose the partition as follows. Set $\tau=L^{-0.18}$. Choose a maximal subset $Q$ of $C$ with pairwise distances greater than $\tau 2^{-j_C}$. Use its points as centers. Assign each site to its nearest center, breaking ties in a fixed order. Write $G_z$ for the part assigned to center $z\in Q$. By maximality, each site is within $\tau 2^{-j_C}$ of its center, so $\diam G_z\le2\tau 2^{-j_C}$.

To count the parts, take a ball around each $y\in Q$ in $S$ of radius $\tau 2^{-j_C}/4$. These balls are disjoint because the centers are more than $\tau 2^{-j_C}$ apart. Also, for $y,z\in Q$ and $x\in\ball(z,\tau 2^{-j_C}/4)$,
\[
 d(y,x)\le d(y,z)+d(z,x)
 \le\diam C+\tau 2^{-j_C}/4\le8\cdot2^{-j_C}.
\]
For each $y\in Q\subseteq C$, the index $j_C$ ends a day, so \eqref{eq:end} gives $g_{j_C}(y)<L^{0.58}$. Thus by \eqref{eq:ratio}, for each $y\in Q$,
\[
 \frac{|\ball(y,\tau 2^{-j_C}/4)|}
 {|\bigcup_{z\in Q}\ball(z,\tau 2^{-j_C}/4)|}
 \ge\frac{|\ball(y,\tau 2^{-j_C}/4)|}{|\ball(y,8\cdot2^{-j_C})|}
 \ge\exp(-O(\tau^{-11/10}L^{0.58})).
\]
Summing the cardinalities of the disjoint balls gives
\[
 1=\sum_{y\in Q}\frac{|\ball(y,\tau 2^{-j_C}/4)|}
 {|\bigcup_{z\in Q}\ball(z,\tau 2^{-j_C}/4)|}
 \ge |Q|\exp(-O(\tau^{-11/10}L^{0.58})).
\]
Taking logarithms on both sides and substituting $\tau=L^{-0.18}$ yields
\[
 \ln|Q|\lesssim \tau^{-11/10}L^{0.58}=L^{0.778},\qquad
 \tau\ln m=L^{-0.18}L=L^{0.82}.
\]
Consequently,
\begin{align*}
 \E\biggl[\sum_{\ell:\,u_\ell\ne\bot}d(u_\ell,s_\ell^{\rm pos})\biggr]
 &\le6e\cdot2^{-j_C}(\ln|Q|+\tau\ln m)\\
 &\lesssim e\cdot2^{-j_C}(L^{0.778}+L^{0.82})
 \lesssim eL^{0.82}2^{-j_C}.
\end{align*}
\end{pf}

\section{Child Selection and the Role of Shared Randomness}\label{sec:child}
We construct $\SelectChild(A,\cdot)$ at a parent $A$. We verify Requirement~\ref{req:child} in Section~\ref{sub:virtual} and then derive sufficient conditions on the prices for \eqref{goal:child}. Throughout, fix the tree $\mathcal T$, the input sequence $(B_t)_{t=1}^{t_{\max}(A)}$ for child selection, and the comparison assignment $M_A$.

\subsection{A virtual assignment with prices}\label{sub:virtual}
For each $C\in\ch(A)$ draw a real number $Z_C$ once and use it at all times $t$ as the price of $C$. We first describe child selection for arbitrary prices $(Z_C)_{C\in\ch(A)}$ and specify the form of the random prices in Section~\ref{sub:far}.

For each child $B$, split the requests with $B_t=B$ into the first $b(B)$ arrivals and all later arrivals. We call request $t$ a \emph{within-capacity request} if $N_t(B_t)\le b(B_t)$ and an \emph{excess request} if $N_t(B_t)>b(B_t)$. For example, if we choose $C_t\ne B_t$ for a within-capacity request, Step~3 of Section~\ref{sub:procedures} passes a special request to the site selection procedure.

In addition to the children $(C_1,\ldots,C_t)$ actually returned, we maintain an assignment of all requests through time $t$ and update it on each arrival. We call this the \emph{virtual assignment}.

In the virtual assignment, we assign each within-capacity request to the child in which it arrived. At each child $C$ this reserves $\min\{N_t(C),b(C)\}$ servers, leaving residual capacity $(b(C)-N_t(C))_+$. Let $\mathcal M_t$ consist of all assignments of the excess requests through time $t$ to these residual capacities. Since $t\le b(A)$, we have
\[
 \sum_{C\in\ch(A)}(b(C)-N_t(C))_+
 =b(A)-t+\sum_{C\in\ch(A)}(N_t(C)-b(C))_+,
\]
so the total residual capacity suffices for all excess requests. For an excess request arriving in child $B$ and assigned to child $C$, use the edge cost
\[
                \delta_A(B,C)-Z_C
\]
and maintain an assignment $M_t^{\rm v}\in\mathcal M_t$ minimizing the sum of these costs. A higher price $Z_C$ makes a child more attractive as a destination.

Distinguish individual servers. Let $\mathcal U_t$ consist of all servers reserved for within-capacity requests or used by $M_t^{\rm v}$. Starting with $\mathcal U_0=\varnothing$, choose an optimum at each step such that
\[
 \mathcal U_{t-1}\subset\mathcal U_t,\qquad |\mathcal U_t\setminus\mathcal U_{t-1}|=1.
\]
The procedure $\SelectChild$ returns the child $C_t$ containing the unique server in $\mathcal U_t\setminus\mathcal U_{t-1}$. Break ties in a predetermined order.

\begin{lemma}\label{lem:aug}
For any prices $(Z_C)_{C\in\ch(A)}$, this choice is always possible and $\SelectChild(A,\cdot)$ satisfies Requirement~\ref{req:child}.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:aug}}
First suppose $N_t(B_t)>b(B_t)$. Form a bipartite graph with requests and servers as vertices. Take the symmetric difference of the old optimum $M_{t-1}^{\rm v}$ and an arbitrary optimum in $\mathcal M_t$. Each vertex is incident to at most one edge from each solution, so the symmetric difference consists of alternating paths and cycles.

Consider a component that does not contain the new request. Let $P$ and $P'$ be its old and new edge sets, respectively. Replacing $P$ by $P'$ in the old assignment gives a solution in $\mathcal M_{t-1}$. Conversely, replacing $P'$ by $P$ in the new assignment gives a solution in $\mathcal M_t$. Thus
\[
 \sum_{(B,C)\in P}(\delta_A(B,C)-Z_C)
 \le\sum_{(B,C)\in P'}(\delta_A(B,C)-Z_C)
 \le\sum_{(B,C)\in P}(\delta_A(B,C)-Z_C).
\]
The first inequality follows from optimality of the old solution and the second from optimality of the new one. The two costs are equal, so we may restore the old edges on every such component while preserving optimality.

Denote the resulting optimum by $M_t^{\rm v}$. It differs from $M_{t-1}^{\rm v}$ only along the alternating path starting at the new request. Every earlier excess request is matched in both solutions and hence is internal if it lies on the path. The first edge belongs to $M_t^{\rm v}$, so the path ends at a server that was previously free. The internal servers are used in both solutions. Only the last server is added to $\mathcal U_t$.

Now suppose $N_t(B_t)\le b(B_t)$. If $B_t$ has a free server, reserve it. Since $M_{t-1}^{\rm v}\in\mathcal M_t\subseteq\mathcal M_{t-1}$, we can take $M_t^{\rm v}=M_{t-1}^{\rm v}$.

If $B_t$ is full, earlier within-capacity requests have reserved only $N_{t-1}(B_t)<b(B_t)$ servers, so we can choose a server used by $M_{t-1}^{\rm v}$ in $B_t$. Remove its edge and reserve this server. The remaining assignment is optimal for the instance with both endpoints of the edge deleted. Indeed, any improvement would improve $M_{t-1}^{\rm v}$ upon restoration of the edge. Reinsert the displaced excess request and apply the alternating path argument above. The server reserved in $B_t$ remains in use, and the last server of the path is newly used.

For each child $C$, its output count $\sum_{i=1}^t\ind{C_i=C}$ equals the number of servers in $\mathcal U_t$ belonging to $C$ and is at most $b(C)$. If $N_t(B_t)>b(B_t)$, every server in $B_t$ already belongs to $\mathcal U_{t-1}$, so $C_t\ne B_t$. This proves both parts of Requirement~\ref{req:child}.
\end{pf}

\subsection{Comparing optimal virtual assignment costs}
For an excess request sent from $B$ to $C$, adding the price $Z_B$ of its origin $B$ to the edge cost gives $\delta_A(B,C)+Z_B-Z_C$. This may be negative. For each origin $B$ we therefore add the same correction to every destination $C$. We call the correction the \emph{error} $T_B$. For each $B$ we assume that $T_B$ is a nonnegative random variable satisfying
\begin{equation}\label{eq:pricecondition}
 Z_C-Z_B\le\delta_A(B,C)+T_B\quad(\text{all }C),\qquad
 \E[T_B]\le 2^{-j_B}.
\end{equation}
The expectation is over the draws determining the prices and the error $T_B$. Section~\ref{sec:price} constructs prices and errors with these properties.

Add $Z_B+T_B$ to the virtual edge cost to obtain $\widehat\delta_A(B,C)$. Define the potential $\Phi_t$ to be the minimum total cost under these modified costs. That is,
\[
 \widehat\delta_A(B,C)=\delta_A(B,C)+Z_B-Z_C+T_B,\qquad
 \Phi_t=\min_{M\in\mathcal M_t}\sum_{(B,C)\in M}\widehat\delta_A(B,C),
\]
where the sum counts edges with multiplicity. For an assignment $M$ of excess requests alone, we also write $\cost_{\delta_A}(M)=\sum_{(B,C)\in M}\delta_A(B,C)$. The costs $\widehat\delta_A$ are nonnegative. Since the number of excess requests from each $B$ is the same in every assignment in $\mathcal M_t$, the minimizer $M_t^{\rm v}$ also attains this minimum. Set $\Phi_0=0$ and denote the potential increment on arrival $t$ by $\Delta\Phi_t=\Phi_t-\Phi_{t-1}$.

\begin{lemma}\label{lem:total}
For every realization, $\Delta\Phi_t\ge0$. Moreover,
$\sum_t\E[\Delta\Phi_t]\le3\cost_{\delta_A}(M_A)$. The expectation is over the draws determining the prices and errors for child selection.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:total}}
A within-capacity arrival gives $\mathcal M_t\subseteq\mathcal M_{t-1}$, so $\Phi_t\ge\Phi_{t-1}$. For an excess arrival, removing the new request's edge from $M_t^{\rm v}$ gives a solution in $\mathcal M_{t-1}$. If the removed edge has destination $C$, then
\[
 \Phi_{t-1}\le\Phi_t-\widehat\delta_A(B_t,C)\le\Phi_t .
\]
The first inequality uses optimality at time $t-1$ and the second uses \eqref{eq:pricecondition}.

To bound $\sum_t\Delta\Phi_t=\Phi_{t_{\max}(A)}$, we transform the comparison assignment $M_A$ into a solution in $\mathcal M_{t_{\max}(A)}$. Reassign the within-capacity requests to their origins one by one and fix their assignments, resolving all choices in a predetermined order. For an edge $B\to C$, if $B=C$, fix it as it stands. If $B\ne C$ and $B$ has spare capacity, replace the edge by $B\to B$. If $B\ne C$ and $B$ is full, at most $b(B)-1$ servers in $B$ have been fixed, so there is an unfixed edge $D\to B$. In this case make the exchange
\[
 (B\to C,\ D\to B)\quad\longmapsto\quad (B\to B,\ D\to C).
\]
By the triangle inequality, the new edges satisfy
\[
 \delta_A(B,B)+\delta_A(D,C)=\delta_A(D,C)
 \le\delta_A(D,B)+\delta_A(B,C).
\]

Remove the fixed within-capacity requests and denote the remaining assignment by $M^{\rm ref}$. At each origin $B$ of an excess request, within-capacity requests occupy all $b(B)$ servers. Thus every $(B,C)\in M^{\rm ref}$ satisfies $B\ne C$. Interchanging $B$ and $C$ in \eqref{eq:pricecondition} gives $Z_B-Z_C\le\delta_A(B,C)+T_C$. Hence
\begin{align*}
 \E[\widehat\delta_A(B,C)]
 &=\delta_A(B,C)+\E[Z_B-Z_C]+\E[T_B]\\
 &\le2\delta_A(B,C)+\E[T_C]+\E[T_B]\\
 &\le2\delta_A(B,C)+2^{-j_C}+2^{-j_B}\\
 &\le2\delta_A(B,C)+\rho(B,C)\le3\delta_A(B,C).
\end{align*}
The third line uses the expectation bound in \eqref{eq:pricecondition}. The fourth uses $B\ne C$ and the definition of the comparison metric $\delta_A$ in \eqref{eq:metric}. Thus
\begin{align*}
 \sum_t\E[\Delta\Phi_t]
 &=\E[\Phi_{t_{\max}(A)}]\\
 &\le \E\biggl[\sum_{(B,C)\in M^{\rm ref}}\widehat\delta_A(B,C)\biggr]\\
 &\le 3\sum_{(B,C)\in M^{\rm ref}}\delta_A(B,C)\\
 &=3\cost_{\delta_A}(M^{\rm ref})\le3\cost_{\delta_A}(M_A).
\end{align*}
The first inequality uses $M^{\rm ref}\in\mathcal M_{t_{\max}(A)}$. Since $M^{\rm ref}$ is determined by the comparison assignment and the fixed order, we can apply the expected cost bound above to each edge. The last inequality holds because no exchange increases the comparison cost.
\end{pf}

\subsection{The selected child and the derivative of the optimal value}\label{sub:derivative}
Lemma~\ref{lem:total} bounds the sum of the expected increments. To relate this bound to the cost of child selection, we study how $\Delta\Phi_t$ varies with one random draw.

From now on, prices and errors are functions of finitely many independent exponential random variables, each of rate $1$ with density $e^{-u}$ for $u\ge0$. Vary one draw $u$ and fix all the others. For every such choice, we assume that each price and error is a continuous piecewise linear function of $u$ with finitely many pieces, and that each error is nondecreasing. Section~\ref{sub:far} specifies the form of the prices.

Fix time $t$. Write $C_t(u)$ for the child selected at value $u$. In $Z'_{C_t(u)}(u)$, we first fix the child chosen at $u$ and then differentiate only its price. Thus this notation means
$\left.\frac{d}{dv}Z_{C_t(u)}(v)\right|_{v=u}$.

\begin{lemma}\label{lem:deriv}
For almost every $u$,
\[
 (\Delta\Phi_t)'(u)
 = Z'_{B_t}(u)-Z'_{C_t(u)}(u)+\ind{N_t(B_t)>b(B_t)}T'_{B_t}(u)
 \ge Z'_{B_t}(u)-Z'_{C_t(u)}(u).
\]
\end{lemma}
\begin{pf}{Lemma~\ref{lem:deriv}}
Fix $u$. The servers used by $M_t^{\rm v}$ together with those reserved for within-capacity requests form $\mathcal U_t$. Hence
\begin{align*}
 \sum_{(B,C)\in M_t^{\rm v}} Z_C
 +\sum_{\substack{i\le t\\N_i(B_i)\le b(B_i)}}Z_{B_i}
 &=\sum_{i=1}^t Z_{C_i},\\
 \sum_{(B,C)\in M_t^{\rm v}} Z_B
 +\sum_{\substack{i\le t\\N_i(B_i)\le b(B_i)}}Z_{B_i}
 &=\sum_{i=1}^t Z_{B_i}.
\end{align*}
The first line uses the fact that the unique server in $\mathcal U_i\setminus\mathcal U_{i-1}$ belongs to $C_i$. The second sums the price of the origin $B_i$ of request $i$ over all $t$ requests. Subtracting the first identity from the second gives
\[
 \sum_{(B,C)\in M_t^{\rm v}}(Z_B-Z_C)=\sum_{i=1}^t(Z_{B_i}-Z_{C_i}).
\]
Since the number of excess requests from each $D$ is $(N_t(D)-b(D))_+$, we obtain
\begin{align*}
 \Phi_t
 &=\cost_{\delta_A}(M_t^{\rm v})+\sum_{i=1}^{t}(Z_{B_i}-Z_{C_i})
   +\sum_{D\in\ch(A)}(N_t(D)-b(D))_+ T_D ,\\
 \Delta\Phi_t
 &=\cost_{\delta_A}(M_t^{\rm v})-\cost_{\delta_A}(M_{t-1}^{\rm v})
   +Z_{B_t}-Z_{C_t}+\ind{N_t(B_t)>b(B_t)}T_{B_t}.
\end{align*}
The assignments $M_t^{\rm v},M_{t-1}^{\rm v}$ in the first two terms of $\Delta\Phi_t$ depend on $u$. For $t_0\in\{t-1,t\}$, writing the dependence on $u$ explicitly gives
\[
 \Phi_{t_0}(u)=\min_{M\in\mathcal M_{t_0}}\sum_{(B,C)\in M}\widehat\delta_A(B,C;u).
\]
The cost of each assignment $M$ is continuous and piecewise linear in $u$. The minimum $\Phi_{t_0}$ of finitely many such functions is also continuous and piecewise linear. Exclude all breakpoints and all intersections of segments with different slopes. At any remaining point, every minimizing function stays minimal in a neighborhood, and tied minimizers have the same slope. We may therefore differentiate the two optimal values while holding the chosen assignments fixed. Their distance costs are constant, so
\begin{align*}
 (\Delta\Phi_t)'(u)
 &=Z'_{B_t}(u)-Z'_{C_t(u)}(u)+\ind{N_t(B_t)>b(B_t)}T'_{B_t}(u)\\
 &\ge Z'_{B_t}(u)-Z'_{C_t(u)}(u).
\end{align*}
The inequality follows from monotonicity of the error $T_{B_t}(u)$.
\end{pf}

\paragraph{From slopes to probabilities.}
Let $\mathcal F$ be the event of interest. For example, in Section~\ref{sub:far} we consider the event that $\rho(B_t,C_t)$ exceeds a given distance. Choose a threshold $\ell\ge0$ determined by all draws except $u$ and let $\mathcal W=\{u\ge\ell\}$. Suppose that for a constant $\lambda>0$ we have, almost everywhere on this half-line,
\[
 Z'_{B_t}(u)-Z'_{C_t(u)}(u)\ge\lambda\ind{\mathcal F}.
\]
Fix all other draws and integrate against the exponential density to obtain
\begin{align*}
 \lambda\Pr_u[\mathcal W\cap\mathcal F]
 &=\int_\ell^\infty\lambda\ind{\mathcal F}e^{-u}\,du\\
 &\le\int_\ell^\infty\bigl(Z'_{B_t}(u)-Z'_{C_t(u)}(u)\bigr)e^{-u}\,du\\
 &\le\int_\ell^\infty(\Delta\Phi_t)'(u)e^{-u}\,du\\
 &=-\Delta\Phi_t(\ell)e^{-\ell}+\int_\ell^\infty\Delta\Phi_t(u)e^{-u}\,du\\
 &\le\int_\ell^\infty\Delta\Phi_t(u)e^{-u}\,du
 =\E_u[\Delta\Phi_t\ind{\mathcal W}].
\end{align*}
The first inequality uses our hypothesis on the half-line and the second uses Lemma~\ref{lem:deriv}. The fourth line follows by integration by parts.
Since $\Delta\Phi_t(u)$ is continuous and piecewise linear with finitely many pieces, $\lim_{u\to\infty}\Delta\Phi_t(u)e^{-u}=0$. At the lower endpoint we used Lemma~\ref{lem:total}, which gives $\Delta\Phi_t(\ell)\ge0$. Averaging over the remaining draws yields
\begin{equation}\label{eq:integral}
 \lambda\Pr[\mathcal W\cap\mathcal F]\le \E[\Delta\Phi_t\ind{\mathcal W}].
\end{equation}

\subsection{Probability of choosing a distant child}\label{sub:far}
To bound the probability of $C_t\ne B_t$, we can vary only the price $Z_{B_t}$ of child $B_t$. To bound the probability that $\rho(B_t,C_t)$ is large, we can share randomness with nearby children. If a common draw $u$ gives $Z'_{B_t}(u)=Z'_{C_t(u)}(u)$, the derivative of the price difference vanishes. We exploit this cancellation to keep price differences between nearby children small enough for \eqref{eq:pricecondition}, while ensuring that for a distant destination the relevant draw gives $Z'_{B_t}(u)>0$ and $Z'_{C_t(u)}(u)=0$.

Fix a sufficiently large absolute constant $K$ satisfying Lemma~\ref{lem:packing}. Give each child $B$ a private draw $\xi_B$. For child $B$, at each scale $j$ in its interval $j_A<j\le j_B$, let $\mathcal I_j(B)$ be a finite nonempty set indexing the draws it uses. Outside the interval set it to the empty set. For each pair $(j,\iota)$ with $\iota\in\mathcal I_j(B)$ for some child, generate a draw $\xi_{j,\iota}$. Children using the same index at the same scale share this draw. All private draws $\xi_B$ and all draws $\xi_{j,\iota}$ indexed by pairs are mutually independent exponential random variables of rate $1$.

The price of child $B$ is the sum of one private term and one shared term per scale. Each shared term is the maximum of a collection of affine functions. For real $\alpha_{B,j,\iota}$ and positive $\beta_{j,\iota}$, set
\begin{equation}\label{eq:price}
 Z_B=\frac{L^{0.82}2^{-j_B}}{K}\xi_B+
 \sum_{j_A<j\le j_B}\max_{\iota\in\mathcal I_j(B)}
 \{\alpha_{B,j,\iota}+\beta_{j,\iota}\xi_{j,\iota}\}.
\end{equation}
The tree $\mathcal T$ determines the index sets and coefficients. We then draw $\xi_B$ and $\xi_{j,\iota}$ from the random stream for child selection at parent $A$. In particular, children using the same pair $(j,\iota)$ share the slope $\beta_{j,\iota}$ even when their intercepts differ. As a function of any one draw, each price is a constant plus the maximum of finitely many affine functions. This gives the continuous piecewise linearity required in Section~\ref{sub:derivative}.

We impose two conditions on the index sets and coefficients. The first bounds the distance between children sharing a draw. The second concerns the minimum coefficient $\beta_j^{\min}(B)$ at each scale.
\begin{align}
 &\rho(B,C)>4\cdot2^{-j}\ \Longrightarrow\
 \mathcal I_j(B)\cap\mathcal I_j(C)=\varnothing,\label{eq:disjoint}\\
 &\beta_j^{\min}(B)=\min_{\iota\in\mathcal I_j(B)}\beta_{j,\iota},\qquad
 \sum_{j_A<j\le j_B}\frac{2^{-j}}{\beta_j^{\min}(B)}\lesssim1 .\label{eq:beta}
\end{align}

We construct index sets and coefficients satisfying these conditions in Section~\ref{sec:price}. First we use \eqref{eq:disjoint} to bound the probability of a distance exceeding $4\cdot2^{-j}$. In the next subsection we use \eqref{eq:beta} to sum the bounds over all scales.

\begin{lemma}\label{lem:far}
Suppose the prices $Z_B$ satisfy \eqref{eq:price} and the index sets $\mathcal I_j(B)$ satisfy \eqref{eq:disjoint}. Assume that the errors $T_B$ satisfy \eqref{eq:pricecondition} and the piecewise linearity and monotonicity conditions of Section~\ref{sub:derivative}. Then at every time $t$,
\begin{align}
 \frac{L^{0.82}2^{-j_{B_t}}}K\Pr[C_t\ne B_t]&\le\E[\Delta\Phi_t],\label{eq:private}\\
 \beta_j^{\min}(B_t)\Pr[\rho(B_t,C_t)>4\cdot2^{-j}]&\le\E[\Delta\Phi_t]
 \qquad(j_A<j\le j_{B_t}).\label{eq:far}
\end{align}
Probability and expectation are over the exponential draws for child selection, with the tree $\mathcal T$ and input sequence $(B_t)_t$ fixed.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:far}}
Vary the private draw $\xi_{B_t}$ as $u$. For child $B_t$, the definition of $Z_{B_t}$ in \eqref{eq:price} gives
\[
 Z'_{B_t}(u)-Z'_{C_t(u)}(u)=\frac{L^{0.82}2^{-j_{B_t}}}{K}\ind{C_t(u)\ne B_t}.
\]
Apply \eqref{eq:integral} with $\mathcal F=\{C_t\ne B_t\}$ and $\ell=0$. Since $\mathcal W=\{u\ge0\}$, we obtain
\[
 \frac{L^{0.82}2^{-j_{B_t}}}{K}\Pr[C_t\ne B_t]
 \le\E[\Delta\Phi_t\ind{u\ge0}]=\E[\Delta\Phi_t] .
\]

Next fix $j_A<j\le j_{B_t}$ and $\iota\in\mathcal I_j(B_t)$ and vary $\xi_{j,\iota}$ as $u$. Let $\mathcal W_\iota$ be the event that this term attains the maximum for $B_t$. With all other draws fixed, $\mathcal W_\iota$ consists of the values satisfying, for all $\iota'\in\mathcal I_j(B_t)\setminus\{\iota\}$,
\[
 \alpha_{B_t,j,\iota}+\beta_{j,\iota}u
 \ge\alpha_{B_t,j,\iota'}+\beta_{j,\iota'}\xi_{j,\iota'}.
\]
Since $\beta_{j,\iota}>0$, these values form a half-line $u\ge\ell_\iota$. If the term already attains the maximum at $u=0$, set $\ell_\iota=0$.

On $\mathcal W_\iota$, for almost every $u$ we have $Z'_{B_t}(u)=\beta_{j,\iota}$. If the same term attains the maximum for $C_t(u)$, then $Z'_{C_t(u)}(u)=\beta_{j,\iota}$, and otherwise $Z'_{C_t(u)}(u)=0$. In particular, at values of $u$ for which $\mathcal F=\{\rho(B_t,C_t)>4\cdot2^{-j}\}$ occurs, \eqref{eq:disjoint} implies $\iota\notin\mathcal I_j(C_t(u))$, so
\[
 Z'_{B_t}(u)-Z'_{C_t(u)}(u)\ge\beta_j^{\min}(B_t)\ind{\mathcal F}.
\]
For $B_t$ at scale $j$, the candidate values are independent and continuously distributed. The maximum is unique with probability $1$, so $\sum_{\iota\in\mathcal I_j(B_t)}\ind{\mathcal W_\iota}=1$ almost surely. Apply \eqref{eq:integral} to each $\iota$ with $\lambda=\beta_j^{\min}(B_t)$ and sum to obtain
\[
 \beta_j^{\min}(B_t)\sum_\iota\Pr[\mathcal W_\iota\cap\mathcal F]
 \le\sum_\iota\E[\Delta\Phi_t\ind{\mathcal W_\iota}]=\E[\Delta\Phi_t] .
\]
The left-hand side equals $\beta_j^{\min}(B_t)\Pr[\mathcal F]$, proving \eqref{eq:far}.
\end{pf}

\subsection{From the scale of the origin to the scale of the destination}
\begin{proposition}\label{prop:child}
Suppose that the price $Z_B$ has the form \eqref{eq:price}, with index sets and coefficients satisfying \eqref{eq:disjoint} and \eqref{eq:beta}, respectively. Suppose also that the nonnegative errors $T_B$ satisfy \eqref{eq:pricecondition} and are nondecreasing, continuous, and piecewise linear with finitely many pieces in each exponential variable. Then \eqref{goal:child} holds.
\end{proposition}
\begin{pf}{Proposition~\ref{prop:child}}
The probability bounds in Lemma~\ref{lem:far} are expressed in terms of the scale of child $B_t$. We first bound the distance using this scale. For every realization,
\[
 \rho(B_t,C_t)\le10\left(2^{-j_{B_t}}\ind{B_t\ne C_t}
 +\sum_{j_A<j\le j_{B_t}}2^{-j}\ind{\rho(B_t,C_t)>4\cdot2^{-j}}\right).
\]
If $B_t=C_t$, both sides vanish. If $0<\rho(B_t,C_t)\le8\cdot2^{-j_{B_t}}$, the first term suffices. For larger distances, take the smallest $j>j_A$ satisfying $\rho(B_t,C_t)>4\cdot2^{-j}$. Such a $j$ exists at or before $j_{B_t}$. Then
\[
 \rho(B_t,C_t)\le
 \begin{cases}
 \diam(\rho)\le 10\cdot2^{-j}&j=j_A+1,\\
 4\cdot2^{-(j-1)}=8\cdot2^{-j}&j>j_A+1.
 \end{cases}
\]
The first case uses Lemma~\ref{lem:metric} and the second uses minimality of $j$. In either case the summand indexed by $j$ suffices.

We first bound the cost at time $t$ in terms of the scale $2^{-j_{B_t}}$ of child $B_t$.
\begin{align*}
 &\E\left[\rho(B_t,C_t)+L^{0.82}2^{-j_{B_t}}\ind{B_t\ne C_t}\right]\\
 &\quad\le(10+L^{0.82})2^{-j_{B_t}}\Pr[B_t\ne C_t]\\
 &\qquad\quad+10\sum_{j_A<j\le j_{B_t}}2^{-j}\Pr[\rho(B_t,C_t)>4\cdot2^{-j}]\\
 &\quad\le\left(\frac{10+L^{0.82}}{L^{0.82}}K
       +10\sum_{j_A<j\le j_{B_t}}\frac{2^{-j}}{\beta_j^{\min}(B_t)}\right)\E[\Delta\Phi_t]\\
 &\quad\lesssim\E[\Delta\Phi_t] .
\end{align*}
The first inequality uses the preceding distance bound. We then apply \eqref{eq:private} to the probability in the first term and \eqref{eq:far} to each probability in the sum.
The last step uses \eqref{eq:beta}. The second term on the left is proportional to the scale $2^{-j_{B_t}}$ of the origin $B_t$. The target \eqref{goal:child} involves the destination $C_t$ and its scale $2^{-j_{C_t}}$. We compare the sums of these two scales over times when $B_t\ne C_t$.

If $t_{\max}(A)=b(A)$, both the actual output and the comparison assignment use each child to capacity. Thus
\[
 \sum_t2^{-j_{C_t}}=\sum_{D\in\ch(A)}b(D)2^{-j_D}
 =\sum_t2^{-j_{C_t^\star}}.
\]
Subtracting $\sum_t2^{-j_{B_t}}$ from both sides cancels the terms for which the destination equals the origin in each assignment. This gives
\[
 \sum_{t:B_t\ne C_t}(2^{-j_{C_t}}-2^{-j_{B_t}})
 =\sum_{t:B_t\ne C_t^\star}(2^{-j_{C_t^\star}}-2^{-j_{B_t}}).
\]
Dropping the negative terms on the right and rearranging yields
\[
 \sum_{t:B_t\ne C_t}2^{-j_{C_t}}
 \le \sum_{t:B_t\ne C_t}2^{-j_{B_t}}
 +\sum_{t:B_t\ne C_t^\star}2^{-j_{C_t^\star}} .
\]
The comparison cost bounds the last sum. Indeed,
\begin{align*}
 L^{0.82}\sum_{t:B_t\ne C_t^\star}2^{-j_{C_t^\star}}
 &\le L^{0.82}\sum_{t:B_t\ne C_t^\star}\rho(B_t,C_t^\star)\\
 &\le\sum_t\delta_A(B_t,C_t^\star)=\cost_{\delta_A}(M_A).
\end{align*}
The first inequality uses the definition of $\rho$ and the second uses the comparison metric bound $\delta_A\ge L^{1.40}\rho$. Consequently,
\begin{align*}
 &\E\biggl[\sum_t\bigl(\rho(B_t,C_t)+L^{0.82}2^{-j_{C_t}}\ind{B_t\ne C_t}\bigr)\biggr]\\
 &\quad\le\E\biggl[\sum_t\bigl(\rho(B_t,C_t)+L^{0.82}2^{-j_{B_t}}\ind{B_t\ne C_t}\bigr)\biggr]
             +\cost_{\delta_A}(M_A)\\
 &\quad\lesssim\sum_t\E[\Delta\Phi_t]+\cost_{\delta_A}(M_A)\\
 &\quad\lesssim\cost_{\delta_A}(M_A).
\end{align*}
The third line uses the per-request bound in terms of the scale of $B_t$, and the fourth uses Lemma~\ref{lem:total}.

If $t_{\max}(A)<b(A)$, extend the sequence by processing the children $D$ in a fixed order. For each one, append requests arriving in $D$, with their number given by
\[
 b(D)-\sum_{t=1}^{t_{\max}(A)}\ind{C_t^\star=D}.
\]
Assign the added requests to $D$ in the comparison assignment, at cost $\delta_A(D,D)=0$ each. With the same prices and tie-breaking, the online procedure produces identical outputs on the original prefix. Since the costs are nonnegative, applying the bound to the extended sequence gives
\begin{align*}
 &\E\biggl[\sum_{t=1}^{t_{\max}(A)}
       \bigl(\rho(B_t,C_t)+L^{0.82}2^{-j_{C_t}}\ind{B_t\ne C_t}\bigr)\biggr]\\
 &\quad\le\E\biggl[\sum_{t=1}^{b(A)}
       \bigl(\rho(B_t,C_t)+L^{0.82}2^{-j_{C_t}}\ind{B_t\ne C_t}\bigr)\biggr]\\
 &\quad\lesssim\sum_{t=1}^{b(A)}\delta_A(B_t,C_t^\star)
 =\sum_{t=1}^{t_{\max}(A)}\delta_A(B_t,C_t^\star)=\cost_{\delta_A}(M_A).
\end{align*}
\end{pf}

\section{Constructing the Prices and Proving the Main Theorem}\label{sec:price}
\subsection{Indexing shared randomness by speed and center}
To apply Proposition~\ref{prop:child}, we specify the index sets $\mathcal I_j(B)$ and coefficients for the price $Z_B$ in \eqref{eq:price}. At scale $j$ we index a draw by a pair consisting of the speed $\nu_j(x_B)$ at the representative $x_B$ and a center $z$ near $x_B$.

Fix a parent $A$ and an index $j_A<j\le\max_{D\in\ch(A)}j_D$. Start with $\mathcal Z_j=\varnothing$ and scan the points $v\in S$ in nondecreasing order of their weight $w_j(v)$ from Section~\ref{sec:growth}, breaking ties in a fixed order. If for every $z\in\mathcal Z_j$ we have $d(v,z)>2^{-j}/8$, add $v$ to $\mathcal Z_j$. Then for every $v\in S$ there is a center satisfying
\begin{equation}\label{eq:cover}
 d(v,z)\le2^{-j}/8,\qquad w_j(z)\le w_j(v).
\end{equation}
Indeed, we can find such a $z\in\mathcal Z_j$ as follows. If $v\in\mathcal Z_j$, take $z=v$. If $v\notin\mathcal Z_j$, then when we scanned $v$ there was already a center with $d(v,z)\le2^{-j}/8$. Take this center as $z$.

For child $B$, at each scale $j_A<j\le j_B$, set
\[
 \mathcal I_j(B)=\{(\nu_j(x_B),z):z\in\mathcal Z_j,\
 d(x_B,z)\le2^{-j},\ w_j(z)\le2w_j(x_B)\},
\]
and for $j>j_B$, set $\mathcal I_j(B)=\varnothing$. Inside the interval, \eqref{eq:cover} ensures $\mathcal I_j(B)\ne\varnothing$. If distinct children $B,C$ share $(\nu,z)\in\mathcal I_j(B)\cap\mathcal I_j(C)$, then $j\le\min(j_B,j_C)$, so
\[
 \rho(B,C)\le d(x_B,z)+d(z,x_C)+2^{-j_B}+2^{-j_C}\le4\cdot2^{-j} .
\]
This proves \eqref{eq:disjoint}.

For $v\in S$, $z\in\mathcal Z_j$, and $u\ge0$, define the value that center $z$ offers at site $v$ by
\begin{equation}\label{eq:theta}
 \theta_j(v,z;u)
 = w_j(z)\cdot(2^{-j}-2d(v,z))
 -4\cdot2^{-j}\cdot(w_j(z)-w_j(v))_+
 +\frac{2^{-j}u}{K w_j(z)}.
\end{equation}
The first term decreases with $d(v,z)$. When $w_j(z)>w_j(v)$, the second subtracts an amount proportional to the difference in weights. The third multiplies the draw $u$ by a coefficient inversely proportional to $w_j(z)$.

We maximize only over candidates in $\mathcal I_j(B)$ and multiply the value by the speed-dependent factor $L^{1/4}\nu$. Define the shared term inside the interval and the price by
\begin{align*}
 F_{B,j}&=\max_{(\nu,z)\in\mathcal I_j(B)}
 L^{1/4}\nu\cdot\theta_j(x_B,z;\xi_{j,(\nu,z)}),\\
 Z_B&=\frac{L^{0.82}2^{-j_B}}K\xi_B+\sum_{j_A<j\le j_B}F_{B,j},
\end{align*}
and set $F_{B,j}=0$ for $j>j_B$. Taking $v=x_B$ in \eqref{eq:cover} gives a center $z$ that satisfies, for every $u\ge0$,
\[
 \theta_j(x_B,z;u)\ge w_j(z)\cdot(2^{-j}-2d(x_B,z))
 \ge w_j(z)\cdot(2^{-j}-2\cdot2^{-j}/8)
 =\tfrac34\,2^{-j}w_j(z)>0 .
\]
Since this $z$ satisfies $(\nu_j(x_B),z)\in\mathcal I_j(B)$, we have $F_{B,j}>0$ throughout the interval.

\paragraph{Minimum coefficients and processing time.}
In the formula for $Z_B$ in \eqref{eq:price}, the intercepts and slopes are
\[
 \alpha_{B,j,(\nu,z)}=L^{1/4}\nu\cdot\theta_j(x_B,z;0),\qquad
 \beta_{j,(\nu,z)}=\frac{L^{1/4}\nu\,2^{-j}}{K w_j(z)}.
\]
Children referring to the same scale, speed, and center share both the draw and its coefficient. For every $(\nu,z)\in\mathcal I_j(B)$,
\begin{align*}
 \beta_{j,(\nu,z)}
 &=\frac{L^{1/4}\nu_j(x_B)2^{-j}}{K w_j(z)}\\
 &\ge\frac{L^{1/4}\nu_j(x_B)2^{-j}}{2K w_j(x_B)}\\
 &\ge\frac{\nu_j(x_B)2^{-j}}{2K a_j(x_B)} .
\end{align*}
The first inequality uses the candidate condition $w_j(z)\le2w_j(x_B)$, and the second uses \eqref{eq:w}. The same lower bound holds for the minimum, so
\[
 \beta_j^{\min}(B)\ge\frac{\nu_j(x_B)2^{-j}}{2K a_j(x_B)},\qquad
 \sum_{j_A<j\le j_B}\frac{2^{-j}}{\beta_j^{\min}(B)}
 \le2K\sum_{j_A<j\le j_B}\frac{a_j(x_B)}{\nu_j(x_B)}
 \le2K .
\]
The last inequality uses \eqref{eq:day}. Indeed, since $x_B\in Q_E\subseteq E$, the interval $j_A<j\le j_B$ is exactly one day at $x_B$. This proves \eqref{eq:beta}.

\subsection{A common error bound for all destinations}
We turn to the price difference condition \eqref{eq:pricecondition}. For each child $B$, we seek an error $T_B$ such that $Z_C-Z_B\le\delta_A(B,C)+T_B$ for all $C\in\ch(A)$. For the analysis we truncate each draw and bound separately the differences of the resulting prices and the excess above the truncation thresholds.

For a shared draw $\xi_{j,(\nu,z)}$ the threshold depends on $d(x_B,z)$, and for a private draw $\xi_C$ it depends on $d(x_B,x_C)$. For the private draw we also use the bound $L^{0.58}$ on the squared weight at the endpoint $j_C$. Indeed, since $\chi_{j_C}(x_C)=1$, equations \eqref{eq:w} and \eqref{eq:end} give
\[
 w_{j_C}(x_C)^2\le\sqrt L\,a_{j_C}(x_C)^2<L^{0.58}.
\]
With this exponent, the product $L^{0.82}L^{0.58}$ in the private term matches the multiplier $L^{1.40}$ in the comparison metric.

For the analysis, in the range $j_A<j\le\max_{D\in\ch(A)}j_D$, consider at each scale $j$ all pairs satisfying
\[
 \nu\in\{\nu_j(x_D):D\in\ch(A),\ j\le j_D\},\qquad z\in\mathcal Z_j.
\]
Assign a draw $\xi_{j,(\nu,z)}$ to every such pair, supplementing the draws of Section~\ref{sub:far} with independent rate-$1$ exponential variables for the remaining pairs. Define thresholds $h^B_{j,(\nu,z)},h^B_C$ and truncated draws by
\begin{align*}
 h^B_{j,(\nu,z)}&=\frac K8w_j(z)^2\sqrt{1+2^jd(x_B,z)},&
 h^B_C&=\frac K8 L^{0.58}(1+2^{j_C}d(x_B,x_C)),\\
 \widehat\xi_{j,(\nu,z)}&=\min\{\xi_{j,(\nu,z)},h^B_{j,(\nu,z)}\},&
 \widehat\xi_C&=\min\{\xi_C,h^B_C\}.
\end{align*}
For each $C$, use $B$ as the reference child when truncating. Substituting the truncated draws $\widehat\xi$ into $F_{C,j},Z_C$ gives $\widehat F_{C,j},\widehat Z_C$. Weighting each excess by its coefficient, set
\begin{equation}\label{eq:T}
 T_B=\sum_{j,\nu,z}\frac{L^{1/4}\nu\,2^{-j}}{K w_j(z)}
             (\xi_{j,(\nu,z)}-h^B_{j,(\nu,z)})_+
 +\sum_{C\in\ch(A)}\frac{L^{0.82}2^{-j_C}}K(\xi_C-h^B_C)_+.
\end{equation}
The first sum counts each combination of scale $j$ and pair $(\nu,z)$ once.

As a function of each draw, $T_B$ is nonnegative, nondecreasing, continuous, and piecewise linear with finitely many pieces because the sum is finite. For $j_A<j\le j_C$, let $(\nu,z)$ be a maximizer in $F_{C,j}$. It remains a candidate after truncation, so
\begin{align*}
 0\le F_{C,j}-\widehat F_{C,j}
 &\le L^{1/4}\nu\bigl(\theta_j(x_C,z;\xi_{j,(\nu,z)})
         -\theta_j(x_C,z;\widehat\xi_{j,(\nu,z)})\bigr)\\
 &=\frac{L^{1/4}\nu\,2^{-j}}{K w_j(z)}
        (\xi_{j,(\nu,z)}-h^B_{j,(\nu,z)})_+ .
\end{align*}
Thus
\begin{align*}
 0\le Z_C-\widehat Z_C
 &=\frac{L^{0.82}2^{-j_C}}K(\xi_C-h^B_C)_+
    +\sum_{j_A<j\le j_C}(F_{C,j}-\widehat F_{C,j})\\
 &\le T_B .
\end{align*}
The last inequality adds the remaining nonnegative terms in the definition of $T_B$ in \eqref{eq:T}. Since $Z_B\ge\widehat Z_B$,
\begin{equation}\label{eq:trunc}
 Z_C-Z_B=(Z_C-\widehat Z_C)+\widehat Z_C-Z_B
 \le T_B+\widehat Z_C-Z_B\le T_B+\widehat Z_C-\widehat Z_B .
\end{equation}
We now show $\E[T_B]\le 2^{-j_B}$. In Section~\ref{sub:dom} we bound the remaining difference by $\delta_A(B,C)$ for every realization.

\begin{lemma}\label{lem:tails}
If $K$ satisfies the condition in Lemma~\ref{lem:packing}, then for every $B$ we have $\E[T_B]\le2^{-j_B}$. The expectation is over the private and shared draws for a fixed tree $\mathcal T$.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:tails}}
For an exponential random variable of rate $1$, we have $\E\bigl[(\xi-h)_+\bigr]=\int_h^\infty e^{-u}\,du=e^{-h}$. For the shared draws, fix $j,\nu$ and apply Lemma~\ref{lem:packing} with $x=x_B$ to obtain
\[
 \sum_{z\in\mathcal Z_j}\exp(-h^B_{j,(\nu,z)})\lesssim\exp(-\Omega(\sqrt L)).
\]
Thus the contribution of the shared draws at scale $j$ to $\E[T_B]$ is bounded by
\begin{align*}
 &\sum_{\nu,z}\frac{L^{1/4}\nu\,2^{-j}}{K w_j(z)}
     \E\bigl[(\xi_{j,(\nu,z)}-h^B_{j,(\nu,z)})_+\bigr]\\
 &\quad\le \frac{L^{0.73}2^{-j}}K
        \sum_\nu\sum_{z\in\mathcal Z_j}e^{-h^B_{j,(\nu,z)}}\\
 &\quad\lesssim 2^{-j}L^{0.73}(\log\log N)\exp(-\Omega(\sqrt L)).
\end{align*}
The second line uses $w_j(z)\ge1$ and \eqref{eq:rates}. The third applies the preceding bound for each $\nu$ and uses Lemma~\ref{lem:schedule-structure} to bound the number of speeds by $O(\log\log N)$.

For the private draws, we sum separately over the groups $E$ of Section~\ref{sec:tree} whose points share an endpoint $j$ and a speed sequence. For the children $C\subseteq E$, their representatives $x_C$ are distinct points of $Q_E$ and hence are separated by more than $2^{-j}/8$. Also, since $j_C=j$,
$w_j(x_C)^2\le\sqrt L\,a_j(x_C)^2<L^{0.58}$. Thus
\begin{align*}
 h^B_C
 &=\frac K8 L^{0.58}(1+2^jd(x_B,x_C))\\
 &\ge\frac K8 w_j(x_C)^2(1+2^jd(x_B,x_C))\\
 &\ge\frac K8 w_j(x_C)^2\sqrt{1+2^jd(x_B,x_C)} .
\end{align*}
Applying Lemma~\ref{lem:packing} to the representatives of a single group gives
\begin{align*}
 \sum_{\substack{C\in\ch(A)\\C\subseteq E}}e^{-h^B_C}
 &\le\sum_{\substack{C\in\ch(A)\\C\subseteq E}}
 \exp\left(-\frac K8w_j(x_C)^2\sqrt{1+2^jd(x_B,x_C)}\right)\\
 &\lesssim\exp(-\Omega(\sqrt L)).
\end{align*}
Hence the private draws with endpoint $j$ contribute at most
\begin{align*}
 &\sum_{C:\,j_C=j}\frac{L^{0.82}2^{-j}}K\E\bigl[(\xi_C-h^B_C)_+\bigr]\\
 &\quad=\frac{L^{0.82}2^{-j}}K\sum_{E:\,\text{endpoint }j}
            \sum_{\substack{C\in\ch(A)\\C\subseteq E}}e^{-h^B_C}\\
 &\quad\lesssim 2^{-j}L^{0.82}\exp(o(\sqrt L))\exp(-\Omega(\sqrt L)).
\end{align*}
The last line uses \eqref{eq:numE}. For both types of draws, the logarithm of the product of the polynomial in $L$ and the number of groups is $o(\sqrt L)$. Thus for some absolute constant $\eta>0$,
\[
 \E[T_B]\lesssim\sum_{j>j_A}2^{-j}e^{-\eta\sqrt L}
 =2^{-j_A}e^{-\eta\sqrt L}.
\]
Dividing by $2^{-j_B}$ gives
\[
 \frac{\E[T_B]}{2^{-j_B}}
 \lesssim\exp\bigl((j_B-j_A)\ln2-\eta\sqrt L\bigr)
 \le\exp\bigl(L^{0.48}\ln2-\eta\sqrt L\bigr)=o(1).
\]
Here we used the upper bound on the length of a day in \eqref{eq:rates}. Thus for all sufficiently large $L$ we have the uniform bound $\E[T_B]\le2^{-j_B}$.
\end{pf}

\subsection{Differences between truncated prices}\label{sub:dom}
\begin{lemma}\label{lem:dom}
Choose the absolute constant $c$ in the definition of the comparison metric $\delta_A$ in \eqref{eq:metric} sufficiently large. Then for all $B,C$ we have $\widehat Z_C-\widehat Z_B\le\delta_A(B,C)$.
\end{lemma}
\begin{pf}{Lemma~\ref{lem:dom}}
Both sides vanish for $B=C$, so assume $B\ne C$. By the definition of $\delta_A$ in \eqref{eq:metric},
\[
 d(x_B,x_C)+2^{-j_B}+2^{-j_C}=\rho(B,C)\le\frac{\delta_A(B,C)}{cL^{1.40}}.
\]
For the difference of the private terms we have
\begin{align*}
 \frac{L^{0.82}2^{-j_C}}K\widehat\xi_C-\frac{L^{0.82}2^{-j_B}}K\widehat\xi_B
 &\le\frac{L^{0.82}2^{-j_C}}K\widehat\xi_C\\
 &\le\frac{L^{0.82}2^{-j_C}}K h^B_C\\
 &=\frac{L^{1.40}}8(2^{-j_C}+d(x_B,x_C))\\
 &\le\frac{L^{1.40}}8\rho(B,C)\le\frac{\delta_A(B,C)}{8c}.
\end{align*}
The remaining difference is $\sum_{j_A<j\le\max(j_B,j_C)}(\widehat F_{C,j}-\widehat F_{B,j})$. For each $j$ we compare the cap $L^{1.40}2^{-j}$ on $\delta_{A,j}(B,C)$ with the maximum $\delta_A(B,C)/c$ defining $\delta_A$ in \eqref{eq:metric}.

\paragraph{When the cap $L^{1.40}2^{-j}$ exceeds $\delta_A(B,C)/c$.}
Suppose $L^{1.40}2^{-j}>\delta_A(B,C)/c$. Then $2^{-j}>\rho(B,C)\ge\max\{2^{-j_B},2^{-j_C}\}$, so both intervals contain this scale. Furthermore,
\begin{equation}\label{eq:same}
 \nu_j(x_B)=\nu_j(x_C)=\nu,\qquad L^{1/2}\nu^2\rho(B,C)\le\frac{\delta_A(B,C)}c .
\end{equation}
Indeed, by the definition of $\delta_A$ in \eqref{eq:metric},
\[
 \delta_{A,j}(B,C)\le \frac{\delta_A(B,C)}c<L^{1.40}2^{-j}.
\]
The value of $\delta_{A,j}(B,C)$ can be strictly below the cap only if the speeds agree and the minimum selects $L^{1/2}\nu^2\rho(B,C)$.

Let $z$ be a center attaining the maximum in $\widehat F_{C,j}$. Since $d(x_B,z)\le d(x_B,x_C)+2^{-j}\le2\cdot2^{-j}$,
\[
 \widehat\xi_{j,(\nu,z)}\le(K/8)w_j(z)^2\sqrt3\le(K/2)w_j(z)^2 .
\]
Using the same center $z$ and draw $\widehat\xi_{j,(\nu,z)}$, we evaluate $\theta_j$ at $x_B$ to show that
\[
 \widehat F_{B,j}\ge L^{1/4}\nu\cdot\theta_j(x_B,z;\widehat\xi_{j,(\nu,z)}).
\]
If $(\nu,z)\in\mathcal I_j(B)$, this follows from the definition of the shared term $\widehat F_{B,j}$. If $(\nu,z)\notin\mathcal I_j(B)$, then by \eqref{eq:same} the speeds agree, so either the distance or the weight condition fails. In either case, for center $z$ the third term of $\theta_j$ in \eqref{eq:theta} satisfies
\[
 \frac{2^{-j}\widehat\xi_{j,(\nu,z)}}{K w_j(z)}
 \le \frac{2^{-j}(K/2)w_j(z)^2}{K w_j(z)}
 =\frac12\,2^{-j}w_j(z).
\]
If $d(x_B,z)>2^{-j}$, the first term gives
\begin{align*}
 \theta_j(x_B,z;\widehat\xi_{j,(\nu,z)})
 &\le w_j(z)\cdot(2^{-j}-2d(x_B,z))+\tfrac12\,2^{-j}w_j(z)\\
 &\le -2^{-j}w_j(z)+\tfrac12\,2^{-j}w_j(z)<0 .
\end{align*}
If $w_j(z)>2w_j(x_B)$, then $w_j(z)-w_j(x_B)>w_j(z)/2$, so the second term gives
\begin{align*}
 \theta_j(x_B,z;\widehat\xi_{j,(\nu,z)})
 &\le 2^{-j}w_j(z)-4\cdot2^{-j}(w_j(z)-w_j(x_B))+\tfrac12\,2^{-j}w_j(z)\\
 &\le 2^{-j}w_j(z)-2\cdot2^{-j}w_j(z)+\tfrac12\,2^{-j}w_j(z)<0 .
\end{align*}
In both cases $L^{1/4}\nu\cdot\theta_j(x_B,z;\widehat\xi_{j,(\nu,z)})<0<\widehat F_{B,j}$.

Since $\widehat F_{C,j}=L^{1/4}\nu\cdot\theta_j(x_C,z;\widehat\xi_{j,(\nu,z)})$, we have
\[
 \widehat F_{C,j}-\widehat F_{B,j}
 \le L^{1/4}\nu\bigl(\theta_j(x_C,z;\widehat\xi_{j,(\nu,z)})-\theta_j(x_B,z;\widehat\xi_{j,(\nu,z)})\bigr).
\]
Expanding the difference in parentheses gives
\begin{align*}
 &\theta_j(x_C,z;\widehat\xi_{j,(\nu,z)})-\theta_j(x_B,z;\widehat\xi_{j,(\nu,z)})\\
 &\quad=2w_j(z)\cdot\bigl(d(x_B,z)-d(x_C,z)\bigr)\\
 &\qquad-4\cdot2^{-j}\cdot
 \bigl((w_j(z)-w_j(x_C))_+-(w_j(z)-w_j(x_B))_+\bigr).
\end{align*}
For the common center $z$, the two evaluations of $\theta_j$ in \eqref{eq:theta} have the same coefficient of $\widehat\xi_{j,(\nu,z)}$, so the third terms cancel. For the remaining two differences we have
\begin{align*}
 d(x_B,z)-d(x_C,z)&\le d(x_B,x_C),\\
 \bigl|(w_j(z)-w_j(x_C))_+-(w_j(z)-w_j(x_B))_+\bigr|
 &\le |w_j(x_C)-w_j(x_B)|.
\end{align*}
The first line is the triangle inequality and the second uses $|s_+-t_+|\le|s-t|$. Hence
\begin{align*}
 &\widehat F_{C,j}-\widehat F_{B,j}\\
 &\quad\le L^{1/4}\nu\bigl(2w_j(z)d(x_B,x_C)+4\cdot2^{-j}|w_j(x_C)-w_j(x_B)|\bigr)\\
 &\quad\le L^{1/4}\nu\bigl(4L^{1/4}a_j(x_C)d(x_B,x_C)+4\cdot2^{-j}|w_j(x_C)-w_j(x_B)|\bigr)\\
 &\quad\lesssim L^{1/2}\nu\,(a_j(x_B)+a_j(x_C))d(x_B,x_C)\\
 &\quad\le L^{1/2}\nu^2\rho(B,C)
   \left(\frac{a_j(x_B)}{\nu_j(x_B)}+\frac{a_j(x_C)}{\nu_j(x_C)}\right)\\
 &\quad\le\frac{\delta_A(B,C)}c
   \left(\frac{a_j(x_B)}{\nu_j(x_B)}+\frac{a_j(x_C)}{\nu_j(x_C)}\right).
\end{align*}
The third line uses $w_j(z)\le2w_j(x_C)\le2L^{1/4}a_j(x_C)$. Since $d(x_B,x_C)\le\rho(B,C)<2^{-j}$, we can apply Lemma~\ref{lem:wlip} in the fourth line. In the fifth line we divide by the common speed $\nu$. The last step uses \eqref{eq:same}.

Each term in parentheses is the processing time of one job. All scales in this case satisfy $j_A<j\le\min(j_B,j_C)$, so
\begin{align*}
 &\sum_{\substack{j_A<j\le\max(j_B,j_C)\\ L^{1.40}2^{-j}>\delta_A(B,C)/c}}
  (\widehat F_{C,j}-\widehat F_{B,j})\\
 &\quad\lesssim \frac{\delta_A(B,C)}c
 \left(\sum_{j_A<j\le j_B}\frac{a_j(x_B)}{\nu_j(x_B)}
       +\sum_{j_A<j\le j_C}\frac{a_j(x_C)}{\nu_j(x_C)}\right)\\
 &\quad\le\frac{\delta_A(B,C)}c(1+1).
\end{align*}
The last step applies \eqref{eq:day} to the corresponding day at each representative.

\paragraph{When the cap $L^{1.40}2^{-j}$ is at most $\delta_A(B,C)/c$.}
Suppose $L^{1.40}2^{-j}\le\delta_A(B,C)/c$. In this range we use $\widehat F_{B,j}\ge0$ and bound $\widehat F_{C,j}$ directly. If $j>j_C$ then $\widehat F_{C,j}=0$. Suppose therefore that $j\le j_C$ and consider a candidate $(\nu,z)\in\mathcal I_j(C)$. Then $d(x_B,z)\le d(x_B,x_C)+2^{-j}$. By \eqref{eq:w} and $g_j(z)\le\ln m=L$ we have $w_j(z)^2\le\sqrt L+g_j(z)\le2L$. For center $z$ the definition of $\theta_j$ in \eqref{eq:theta} gives
\[\begin{aligned}
 \theta_j(x_C,z;\widehat\xi_{j,(\nu,z)})
 &\le 2^{-j}w_j(z)+\frac{2^{-j}\widehat\xi_{j,(\nu,z)}}{K w_j(z)}\\
 &\le 2^{-j}w_j(z)+\frac{2^{-j}h^B_{j,(\nu,z)}}{K w_j(z)}\\
 &=2^{-j}w_j(z)\left(1+\tfrac18\sqrt{1+2^jd(x_B,z)}\right)\\
 &\le 2^{-j}\sqrt{2L}\left(1+\tfrac18\sqrt{2+2^jd(x_B,x_C)}\right).
\end{aligned}\]
We first dropped negative contributions and then used the bounds on $w_j(z)$ and $d(x_B,z)$. This estimate holds for all candidates, so \eqref{eq:rates} gives
\[\begin{aligned}
 \widehat F_{C,j}
 &\le L^{0.73}\sqrt{2L}\,2^{-j}\left(1+\tfrac18\sqrt{2+2^jd(x_B,x_C)}\right)\\
 &=\sqrt2 L^{1.23}\sqrt{2^{-j}}
   \left(\sqrt{2^{-j}}+\tfrac18\sqrt{2\cdot2^{-j}+d(x_B,x_C)}\right)\\
 &\le\sqrt2(1+\sqrt3/8)L^{1.23}
          \sqrt{2^{-j}\frac{\delta_A(B,C)}{cL^{1.40}}}\\
 &\le2L^{1.23}\sqrt{2^{-j}\frac{\delta_A(B,C)}{cL^{1.40}}}.
\end{aligned}\]
The third line uses $2^{-j}\le\delta_A(B,C)/(cL^{1.40})$ and $d(x_B,x_C)\le\rho(B,C)\le\delta_A(B,C)/(cL^{1.40})$.

If any scales fall in this case, let $j_0$ be the smallest such index. Since $2^{-j_0}\le\delta_A(B,C)/(cL^{1.40})$,
\[\begin{aligned}
 &\sum_{j_0\le j\le\max(j_B,j_C)}(\widehat F_{C,j}-\widehat F_{B,j})\\
 &\quad\le\sum_{j_0\le j\le\max(j_B,j_C)}\widehat F_{C,j}\\
 &\quad\le2L^{1.23}\sqrt{2^{-j_0}\frac{\delta_A(B,C)}{cL^{1.40}}}
          \sum_{i\ge0}2^{-i/2}\\
 &\quad\le\frac{2L^{1.23}}{1-2^{-1/2}}\frac{\delta_A(B,C)}{cL^{1.40}}
 \le7\frac{\delta_A(B,C)}c .
\end{aligned}\]
Combining the private terms and the sums over the two ranges gives, for an absolute constant $c_1$ independent of $c$,
\[
 \widehat Z_C-\widehat Z_B
 \le\frac{\delta_A(B,C)}{8c}
      +c_1\frac{\delta_A(B,C)}c+7\frac{\delta_A(B,C)}c
 \le\delta_A(B,C).
\]
Here $c_1$ is the constant from the sum over the first range. In the last step we chose $c\ge1/8+c_1+7$.
\end{pf}

\Needspace{26\baselineskip}
\subsection{Combining the three guarantees}
\begin{pf}{Theorem~\ref{th:main}}
By Lemmas~\ref{lem:aug} and~\ref{lem:cascade}, $\SelectChild$ satisfies Requirement~\ref{req:child} and $\SelectLocation$ satisfies Requirement~\ref{req:pos}. Fix $K$ as in Lemma~\ref{lem:packing} and then $c$ as in Lemma~\ref{lem:dom}. By \eqref{eq:trunc} and Lemma~\ref{lem:dom},
\[
 Z_C-Z_B\le T_B+\widehat Z_C-\widehat Z_B\le T_B+\delta_A(B,C).
\]
Moreover, Lemma~\ref{lem:tails} gives $\E[T_B]\le2^{-j_B}$, proving both conditions in \eqref{eq:pricecondition}. The error in \eqref{eq:T}, denoted by $T_B$, has the required monotonicity and piecewise linearity. The prices $Z_B$ have the form \eqref{eq:price} and satisfy \eqref{eq:disjoint} and \eqref{eq:beta}. Proposition~\ref{prop:child} therefore gives the guarantee for $\SelectChild$ in \eqref{goal:child}.

We proved the tree bound \eqref{goal:tree} in Proposition~\ref{prop:tree} and the guarantee for $\SelectLocation$ in \eqref{goal:pos} in Proposition~\ref{prop:pos}. Applying Proposition~\ref{prop:reduce} to the three guarantees yields
\[
 \E[\ALG]\lesssim\frac{L^2}{(\ln L)^2}\OPT
 =\frac{(\ln m)^2}{(\ln\ln m)^2}\OPT .
\]
The expectation is over all randomness used in the construction of $\mathcal T$, child selection, and site selection.
\end{pf}

\pdfbookmark[1]{AI Usage and Verification Status}{ai.usage}
\section*{AI Usage and Verification Status}
\markboth{9\quad Constructing the Prices and Proving the Main Theorem}{}
The author used OpenAI's ChatGPT extensively to design the algorithm, develop and check the proofs, and write the paper. Most of the text was generated by ChatGPT. The author has subsequently revised the notation and wording in parts of the manuscript.

The author has personally checked all the mathematical arguments underlying the main theorem and is confident in its correctness.

\clearpage
\begingroup
\small
\pdfbookmark[1]{References}{bib.refs}

\endgroup
\end{document}